\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype,enumitem,needspace,etoolbox}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,linktoc=page]{hyperref}
\usepackage{bookmark}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=0pt}
\makeatletter
\patchcmd{\l@section}{\addvspace{1.0em \@plus\p@}}{\addvspace{3pt}}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0.4em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip 0.85em}{}{}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\proofat}[2]{\hyperref[#1]{Section~\ref*{#2}}}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{\mathbb K}
\newcommand{\E}{\mathbb E}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\V}{\mathcal V}
\newcommand{\Edges}{\mathcal E}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\UU}{\mathcal U}
\newcommand{\cG}{\mathsf c}
\newcommand{\fun}{\mathsf}
\newcommand{\CAT}{\operatorname{CAT}(0)}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gr}{Gr}
\newcommand{\PL}{\mathbf P_{\mathrm{edge}}}
\newcommand{\PD}{\mathbf P_{\mathrm{all}}}

\newcommand{\zz}{\mathbin{\mathrm{z}}}

\newcommand{\bc}{\mathbf{c}}
\newcommand{\bd}{\mathbf{d}}
\newcommand{\be}{\mathbf{e}}

\newcommand{\bm}{\mathbf{m}}

\newcommand{\bu}{\mathbf{u}}

\newcommand{\bx}{\mathbf{x}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\bz}{\mathbf{z}}

\newcommand{\bA}{\mathbf{A}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bC}{\mathbf{C}}
\newcommand{\bD}{\mathbf{D}}
\newcommand{\bE}{\mathbf{E}}
\newcommand{\bF}{\mathbf{F}}

\newcommand{\bI}{\mathbf{I}}
\newcommand{\bJ}{\mathbf{J}}

\newcommand{\bL}{\mathbf{L}}
\newcommand{\bM}{\mathbf{M}}
\newcommand{\bN}{\mathbf{N}}

\newcommand{\bP}{\mathbf{P}}
\newcommand{\bQ}{\mathbf{Q}}
\newcommand{\bR}{\mathbf{R}}
\newcommand{\bS}{\mathbf{S}}
\newcommand{\bT}{\mathbf{T}}
\newcommand{\bU}{\mathbf{U}}
\newcommand{\bV}{\mathbf{V}}
\newcommand{\bW}{\mathbf{W}}
\newcommand{\bX}{\mathbf{X}}
\newcommand{\bY}{\mathbf{Y}}
\newcommand{\bZ}{\mathbf{Z}}

\definecolor{HaoyuBlue}{RGB}{25,90,175}

\title{The Nonexistence of Hadamard Expanders}
\author{Haoyu Wang\\
  \normalsize Penn State University\\
  \small\href{mailto:hjw5492@psu.edu}{\texttt{hjw5492@psu.edu}}
  \and
  Pei Wu\\
  \normalsize Penn State University\\
  \small\href{mailto:pei.wu@psu.edu}{\texttt{pei.wu@psu.edu}}}
\date{}
\hypersetup{pdftitle={The Nonexistence of Hadamard Expanders},
  pdfauthor={Haoyu Wang and Pei Wu}}

\begin{document}
\maketitle
\begin{abstract}
Classical expanders satisfy a uniform Poincar\'e inequality for maps
into Hilbert space. Eskenazis, Mendel, and Naor
(\emph{Inventiones Mathematicae}, 2019) asked whether there exist
\emph{Hadamard expanders}, for which this property extends to every
Hadamard space. We give a quantitative negative answer by constructing
a separable Hadamard space $\X$ in which every $n$-vertex $d$-regular
graph $G$ has Poincar\'e constant
\[
  \gamma(G,\X)\geq \Omega\!\left(\frac{\log n}{\log(2d)}\right).
\]

Using the tensor geometry of OpenAI (2026), we prove that all-pairs
linear communication in characteristic two on bounded-degree graphs
requires $\Omega(\sqrt{\log n})$ field elements per input symbol.
Through duality for a relaxation of this communication problem, we
obtain a lower bound of the same order on the Poincar\'e constant.
A zigzag product argument then strengthens this estimate to the
logarithmic bound above.\footnote{\textbf{Note of this version.} This is a preliminary version, prepared by AI tools and extensive manual edits. We are still working on writting and presentation. And we will release a formal version with detailed AI disclosure later on.}
\end{abstract}

\newpage
\begingroup
\linespread{0.97}\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:introduction}

\subsection{Expansion and the Poincar\'e inequality}\label{sec:background}

Suppose we want to bound the average squared distance among $n$ points
in a metric space. There are $\binom n2$ distances, but we can measure
only a constant number per point. Which pairs should we choose? For points
on the real line, there is a simple answer. Take a bounded-degree expander
on the $n$ indices and measure the distances along its edges. The average
over the edges controls the average over all pairs, no matter where the
points lie on the line.

To state this property, let $G$ be an undirected $d$-regular graph on a
vertex set $\V$ of size $n$, with $d\ge 1$. We allow parallel edges and
loops. The adjacency matrix is symmetric with nonnegative integer entries
and row sums $d$, so each diagonal entry counts that many choices to stay
at the same vertex. Write $\bA$ for this matrix divided by $d$.
For a metric space $\X$ with distance $\dist$, the \emph{Poincar\'e constant}
$\gamma(G,\X)$ is the least $\gamma\ge 0$ such that every choice of
points $(x_i)_{i\in\V}$ in $\X$ satisfies
\begin{equation}\label{eq:poincare}
  \frac{1}{n^2}\sum_{i,j\in\V}\dist(x_i,x_j)^2
  \le \frac{\gamma}{n}\sum_{i,j\in\V}\bA_{ij}\dist(x_i,x_j)^2 .
\end{equation}
We set $\gamma(G,\X)=\infty$ if no finite constant works. The average
on the right samples a uniform vertex and takes one step of the random
walk. For a simple graph this gives the uniform average over edges.

For $n\ge 2$, let $\lambda_2$ be the second largest eigenvalue of $\bA$,
counted with multiplicity. If the $x_i$ are real and $\bx$ is the vector
of their deviations from the mean, the two averages in~\eqref{eq:poincare}
are $2\|\bx\|_2^2/n$ and $2\bx^{\mathsf T}(\bI-\bA)\bx/n$. Thus
$\gamma(G,\R)=1/(1-\lambda_2)$ by the variational formula for $\lambda_2$.
The same bound holds in a Hilbert space by summing the scalar inequality
over an orthonormal basis of the span of the points.

\subsection{Why consider all Hadamard spaces?}\label{sec:motivation}

Summing over coordinates works because the squared Hilbert distance
is a sum of squared scalar differences. What remains of this argument
if we keep only the way distances behave along a segment?

A \emph{geodesic} from $x$ to $y$ is a path $(m_t)_{0\le t\le1}$
with $m_0=x$, $m_1=y$, and $\dist(m_s,m_t)=|s-t|\dist(x,y)$.
Suppose that every pair of points can be joined by a geodesic.
For each triangle formed by three such paths, draw a Euclidean
triangle with the same side lengths. Points on the sides correspond
when they divide the respective sides in the same proportions.
The space is $\CAT$ if the distance between any two points on the
first triangle is at most the distance between their Euclidean
counterparts. A \emph{Hadamard space} is a complete $\CAT$ space.

It suffices to compare a vertex $z$ with a point $m_t$ on the opposite
side from $x$ to $y$, by Bridson and Haefliger~\cite[Definition~II.1.1
and Proposition~II.1.7]{BH99}. In the Euclidean triangle with
vertices $x',y',z'$ corresponding to $x,y,z$, the point corresponding
to $m_t$ is $(1-t)x'+ty'$. Expanding its squared distance to $z'$
gives the equivalent inequality
\begin{equation}\label{eq:cat}
  \dist(z,m_t)^2\le (1-t)\dist(z,x)^2+t\dist(z,y)^2-t(1-t)\dist(x,y)^2
\end{equation}
for every $z$ and $0\le t\le1$. In Hilbert space equality holds.
It suffices to check~\eqref{eq:cat} on one chosen segment per pair.
If $z$ is at time $t$ on any other segment from $x$ to $y$, substitution
gives $\dist(z,m_t)^2\le((1-t)t^2+t(1-t)^2-t(1-t))\dist(x,y)^2=0$.

A sequence of regular graphs of bounded degree and growing order is an
\emph{expander with respect to $\X$} if its Poincar\'e constants in $\X$
are bounded. A \emph{Hadamard expander} is a sequence that works for
every Hadamard space, with the bound allowed to depend on the space.
Such a sequence would let us choose the pairs in~\eqref{eq:poincare}
before seeing either the space or the points.

This would also obstruct coarse embeddings. At bounded degree a
ball of any fixed radius has bounded size, so the graph distance
between two uniform vertices tends to infinity in probability.
A coarse embedding keeps image lengths of edges uniformly bounded and, for each $r>0$,
sends every pair at graph distance above some threshold depending only
on $r$ to points at distance at least $r$. The average squared distance
would then diverge, contradicting~\eqref{eq:poincare}.

\Needspace{12\baselineskip}
\subsection{Main result}\label{sec:result}

Eskenazis, Mendel, and Naor~\cite[Question~19]{EMN19}
recorded the question of whether a Hadamard expander exists, alongside
the question about coarse embeddings. We give a negative answer to
the first question, restated in~\cite[Question~4.17]{EMN25}.
Throughout the paper, logarithms have base two.

\begin{theorem}\label{thm:main}
There exist a separable Hadamard space $\X$ and a universal constant $c>0$
such that every $d$-regular graph $G$ on $n\ge 2$ vertices satisfies
\begin{equation}\label{eq:main}
   \gamma(G,\X)\ge c\,\frac{\log n}{\log(2d)} .
\end{equation}
\end{theorem}
The proof is in \proofat{proof:main}{sec:main-proof}.

Even if the graph can be chosen after $\X$ is known, a bound
$\gamma(G,\X)\le b$ requires $d\ge n^{c/b}/2$. Thus for this one
space, a constant-factor bound on the all-pairs average requires
polynomially many neighbors per vertex in a simple regular graph. This conclusion concerns an average over
pairs and leaves the coarse embedding question open.

\paragraph{What a cut can detect.}
Consider a classical expander sequence, so that $\gamma(G,\R)$ stays
bounded. Mapping the vertices to just two distinct points tests a
single cut, the partition according to which point a vertex receives.
Every such test gives the same ratio as a zero-one function on the
vertices. The theorem shows that even when \emph{all} these tests give
a bounded ratio, a configuration in one fixed Hadamard space can give
a ratio of order at least $\log n$. The convexity in~\eqref{eq:cat}
therefore leaves room for configurations that no scalar test detects.

\paragraph{What communication adds.}
Suppose every vertex has a separate message for every other vertex.
A cut gives a necessary condition on the capacity of the edges crossing
it, since the two sides must exchange enough information to recover
the messages destined for the other side.
On a classical expander a single assignment of capacities meets every
such condition with total capacity linear in the input length.
We show that linear communication in characteristic two requires
$\Omega(\sqrt{\log n})$ times the input length at bounded degree,
even if each vertex can freely mix everything it has received.

The link between the two conclusions is quantitative. We relax the
communication constraints and obtain a dual problem whose
optimal value can be realized by squared distances. This gives a way
to construct the points from the demand for communication on the
graph. It requires neither a prescribed embedding of the graph metric
nor symmetries of the graph.

\subsection{Related work}\label{sec:related}

One can rule out a proposed family by embedding its graph metrics
into a Hadamard space with uniformly bounded distortion.
The cone construction of Gromov~\cite{Gro03} and Kondo~\cite{Kon12}
does this for certain high-girth expanders. Rescale each embedding to make the longest edge have length one. Most pairs
are still at distance $\Omega(\log n)$. Indeed, for fixed $d$ a ball
of radius $(\log n)/(2\log(2d))$ has at most $\sqrt n$ vertices.
This gives a lower bound of order $(\log n)^2$ for these families.

The choice of the family matters even for a fixed space.
Mendel and Naor~\cite[Theorem~1.1]{MN15} constructed a Hadamard space
that admits a sequence of $3$-regular expanders but for which a random
regular graph of fixed degree has Poincar\'e constant
$\Omega((\log n)^2)$ with high probability.
More recently, Tomar~\cite[Theorem~G]{Tomar} obtained lower bounds of at least
logarithmic order for several families of Cayley graphs. His points are weighted
flags, that is, nested subspaces with a height assigned to each.

To extend this approach to arbitrary graphs, we need to choose a
family at each vertex and measure intersections along edges. We use
solution sets of linear equations and measure their dimensions by a
rank obtained from communication. To turn dimension into distance, we adapt the construction
of Cornut~\cite{Cornut} for nested families in a lattice.

The communication bound uses the tensor geometry developed by
OpenAI~\cite{Geometry} and the resulting estimates for Fourier
transforms~\cite{Fourier}. Kominers and Thaler~\cite[Theorem~1.4]{KT26}
used this geometry to bound two-party Arthur--Merlin communication for
inner product via the rank of a Walsh--Hadamard matrix after changes
to its entries. Here the quantity to bound is the total communication
over the edges of a graph. Since a vertex can mix arbitrarily many
coordinates for free, we need a tensor estimate that is uniform in
the number of coordinates at each vertex.

\subsection{Technical overview}\label{sec:overview}

To see where a distance inequality might come from, first route each
message along a path in a connected graph. Suppose that each ordered
pair of distinct vertices has a message of $b$ field elements. Write $\fun h(i,j)$ for the
graph distance and let $\Edges$ count each nonloop edge once. Each
element sent from $i$ to $j$ uses at least $\fun h(i,j)$ edges.
Since $\fun h(i,j)=1$ on each nonloop edge, a capacity of $m$ elements
per edge implies
\[
  b\sum_{i,j\in\V}\fun h(i,j)
     \le m\sum_{ij\in\Edges}\fun h(i,j).
\]
The ratio of these sums has the form we need for~\eqref{eq:poincare}
if we can realize $\fun h$ as a squared distance.

Counting paths gives no such realization. Moreover, if a vertex can
send linear combinations of its inputs and the messages it receives,
individual elements need no longer follow paths. We prove a lower bound
that allows this mixing. The key to finding the points is to choose a
relaxation of linear communication in which the optimal cost equals
a ratio of sums of squared distances.

\paragraph{From tensor geometry to a communication lower bound.}
Place the messages in an $n$-by-$n$ array, with the message from $i$
to $j$ in entry $(i,j)$. Vertex $i$ starts with row $i$ and needs
column $i$. After this transposition each vertex can apply a Fourier
transform to its column for free. A second transposition puts the
transformed entries back in rows. Thus two transpositions implement
the same Fourier transform on all $nb$ coordinates of a row at once.
We work in characteristic two and use the first $n-1$ rows when $n$
is even, so the transform has odd order.

To relax the problem, collect the transmissions on each edge into
a vector shared by its endpoints. Each sending or decoding rule becomes
a local linear equation. We allow any system of such equations that
has a solution exactly when the proposed outputs are correct.
Expressing each required input-output equality as a combination of
these equations assigns a matrix to each edge.
Its rank is at most the number of coordinates shared on that edge.
At each vertex the signed sum of incident matrices must equal the
projection onto its input row minus the projection onto its output
column. We also permit limits of these sums in the Zariski topology,
so every polynomial identity satisfied by the sums must still hold.
The cost $w$ counts all shared coordinates.

These equations can have cyclic dependencies. We select an invertible
subsystem that recovers the outputs at the target and remains invertible
nearby. Composing two copies with the local Fourier transforms gives
a system with $O(w)$ scalar states. Grouped by vertex and stage, each
state block reads at most $d+2$ input or state blocks.

To limit how far a dependency can travel, make $p$ copies of each
coordinate and apply a shift to the copies at every step. Changing
one column of the shift stops all dependencies after $p$ steps, at a
cost of at most one unit of rank per original state. Thus the repeated
Fourier transform lies in the Zariski closure of sums of two matrices.
One has rank $O(w)$, a small fraction of the dimension if we take
$p$ to be a sufficiently large constant times $w/(n^2b)$, rounded up.
In the other, each output block reads at most $r=(d+2)^p$ input blocks.

The difficulty is that each nonzero block can mix all $k=nbp$
coordinates. We adapt the estimate of OpenAI~\cite{Fourier} for a
tensor formed from the columns of the Fourier matrix and the identity.
Place each column vector at one vertex of a triangle. The other two
vertices both record its block index, but only one of them records
its position within the block. Sharing an index with $k$ choices
along a segment costs its length times $\log k$. For the low-rank
matrix, splitting the segment at its midpoint gives the same total
coefficient of $\log k$ as for the Fourier matrix.

The tensor value of a sum is at most the sum of the values. After
dividing out the common
width factor and the number of block rows, the Fourier tensor has
value at least $1.8$, whereas the low-rank term contributes at most
$0.01$. In the remaining term, the block index has at most $r+1$
choices per block row, including the identity. It is shared along
a side of length of order $1/\sqrt{\log n}$. The logarithm of the resulting upper bound
is $O(\log(r+1)/\sqrt{\log n})$. To account for the gap we must have
\[
   \sqrt{\log n}\lesssim\log(r+1)\lesssim\frac{w}{n^2b}\log(2d),
\]
where $\lesssim$ hides a universal constant.

\paragraph{From the communication lower bound to squared distances.}
Give each edge capacity $m$ and let $\cG(G)$ be the infimum of $m/b$
in the relaxation. We seek squared distances with sum one over edges
and sum $\cG(G)$ over ordered pairs.

For this purpose, assign a formal variable $\lambda_i$ to each vertex,
with one variable fixed to zero. Multiply the matrix equality at
vertex $i$ by $\lambda_i$ and sum over $i$. Each edge $ij$ contributes its matrix times
$\lambda_i-\lambda_j$, since its two signs are opposite. On the
other side the row and column projections place the same difference
on the diagonal for the message at $(i,j)$. Each edge matrix factors
through $m$ coordinates. Thus $m$ copies of the diagonal matrix of
edge differences must yield $b$ copies of the diagonal matrix of all
pairwise differences by left and right multiplication, allowing limits.

Any function on these matrices that adds on direct sums and cannot
increase under the conversion bounds $m/b$ from below, once its value
on the edge matrix is one. Duality gives such a function $\fun f$
that attains the full lower bound. On the diagonal entries this says
\[
 \sum_{ij\in\Edges}\fun f(\lambda_i-\lambda_j)=1,\qquad
 \sum_{i,j\in\V}\fun f(\lambda_i-\lambda_j)=\cG(G).
\]
To interpret each summand, consider first two linear maps on a vector
space. Their graphs meet precisely over the kernel of their difference.
Thus the dimension lost in the intersection is the rank of the
difference.

We make this calculation work for $\fun f$ by extending $\fun f/2$
to a rank over a ring in which all products $\lambda_i\lambda_j$
vanish. Allowing limits is crucial here. Scaling a block row
and a block column by reciprocal factors lets us erase the upper
off-diagonal block of a triangular matrix in the limit. Consequently
its value is at least the sum of the diagonal block values, a key
inequality for the extension.

At vertex $i$ take the graph of multiplication by $\lambda_i$, given
by $y=\lambda_i x$. The rank assigns dimension one to each graph and
dimension $1-\fun f(\lambda_i-\lambda_j)/2$ to a pairwise intersection.
Passing to nested families of solution sets gives geodesics, and the
squared distance between the two graphs is twice the dimension lost.
The all-pairs average is now $\cG(G)/n^2$ and the walk average is
$2/(nd)$, since the walk counts both orientations of each edge.
Their ratio is $d\,\cG(G)/(2n)$.

\paragraph{The logarithmic bound.}
There are at most $nd/2$ nonloop edges. Substituting $w\le mnd/2$
in the communication bound gives a Poincar\'e constant of order at
least $\sqrt{\log n}/\log(2d)$. Taking a countable $\ell^2$ product
gives this bound in one space for all graphs. This already rules out
bounded-degree expanders in that space. If a single graph
violated the claimed logarithmic bound, a lazy random walk on it
would give a graph of small enough degree and bounded Poincar\'e
constant to start the zigzag iteration of Mendel and
Naor~\cite{MN14,MN15}. Iteration would produce arbitrarily large
graphs of fixed degree with bounded Poincar\'e constants in that
same space, a contradiction.

\section{Linear communication and the main theorem}\label{sec:communication}

In this section, we put the two parts of the proof in the same model.
For the communication lower bound, the model must allow every linear
protocol. For the geometric construction, it must also allow limits
of certain matrices. We first identify which matrices to use.

\subsection{Sending a message to every vertex}\label{sec:model}

Fix a connected $d$-regular graph $G$ on $\V=\{1,\ldots,n\}$, with $n\ge2$.
Let $\Edges$ be the multiset of its nonloop edges, each counted once.
We work over the field $\K=\overline{\F}_2$, the algebraic closure of $\F_2$.
For an integer $b\ge1$, vertex $i$ holds a vector $\bx_{ij}\in\K^b$
for each $j\in\V$. All these vectors can vary independently. Vertex $j$
must output $\by_{ij}=\bx_{ij}$ for every $i$. Thus the input at $i$ is
row $i$ of the array, and the output at $j$ is column $j$.

In a linear protocol the schedule and all coefficients are fixed in
advance. At each step a vertex sends a linear function of its inputs
and the messages it has received to a neighbor. Local computation is
free. For each edge $e$, let $w_e$ count the field elements sent on $e$
in both directions over all steps. Loop transmissions can be performed locally. The total cost is
$w=\sum_{e\in\Edges}w_e$. We allow any finite number of steps and require
exact recovery on every input. A linear decoder suffices. Indeed, two
inputs giving the same local data must give the same required output,
so the linear output map factors through the linear map giving those data.

\paragraph{Local equations.}
Collect all messages on $e$ in one vector $\bz_e\in\K^{w_e}$.
Each transmission rule is a linear equation at its sender, and each
decoding rule is a linear equation at its receiver. We relax the
protocol by allowing any homogeneous linear equations at vertex $v$
in the variables
\[
   (\bx_{vj})_{j\in\V},\qquad (\by_{iv})_{i\in\V},\qquad
   (\bz_e)_{e\ni v}.
\]
The equations must admit a common choice of the edge vectors if and
only if $\by=\bx$, where $\bx$ and $\by$ list the two arrays in the
same order. In a protocol the schedule determines the edge vectors
uniquely. The equations here need only certify the proposed output.
This description is related to normal realizations of linear codes
on graphs~\cite{FG} and to the local certificates of Braverman and
He~\cite[Section~3]{BH26}.

\paragraph{A rank bound on each edge.}
Write $\HH=\bigoplus_{i,j\in\V}\K^b$ for the space of arrays and
$h=n^2b$ for its dimension. Let $\bS_v$ and $\bT_v$ be the coordinate
projections on $\HH$ that keep row $v$ and column $v$, respectively,
and set all other entries to zero. Orient each edge once, and let
$\eps_{ve}$ be $1$ at its tail, $-1$ at its head, and zero elsewhere.
The signs indicate the two ends even though $-1=1$ in our field.

Local equations with the stated property exist if and only if there
are matrices $\bL_e\in\End(\HH)$ satisfying
\begin{equation}\label{eq:flow}
    \rank\bL_e\le w_e \quad(e\in\Edges),\qquad
    \sum_{e\in\Edges}\eps_{ve}\bL_e=\bS_v-\bT_v\quad(v\in\V).
\end{equation}
To see how a matrix gives local equations, factor
$\bL_e=\bP_e\bQ_e$ through $\K^{w_e}$. At vertex $v$ impose
\begin{equation}\label{eq:local}
   \bS_v\bx-\bT_v\by=\sum_{e\in\Edges}\eps_{ve}\bP_e\bz_e .
\end{equation}
Since $\sum_v\bS_v=\sum_v\bT_v=\bI_h$ and
$\sum_v\eps_{ve}=0$, summing~\eqref{eq:local} gives $\bx-\by=0$.
Conversely, for $\by=\bx$, the choice $\bz_e=\bQ_e\bx$ works because
\[
  \sum_e\eps_{ve}\bP_e\bz_e
   =\left(\sum_e\eps_{ve}\bL_e\right)\bx=(\bS_v-\bT_v)\bx .
\]

For the reverse implication, let $\bD$ be the matrix of all the local
equations, with rows grouped by vertex. Since every solution has
$\bx=\by$, row space duality gives a matrix $\bU$ with
\[
 \ker\bD\subseteq\ker[\,\bI_h\ -\bI_h\ 0\,],
 \qquad \bU\bD=[\,\bI_h\ -\bI_h\ 0\,].
\]
In this product only the rows at $v$ can contribute to input row $v$
or output column $v$. The two endpoint contributions to the coefficient
of $\bz_e$ sum to zero, so write them as $-\eps_{ve}\bP_e$.
Thus the contribution at $v$ is exactly~\eqref{eq:local}.

For each basis input choose one solution with $\by=\bx$ and extend
linearly, giving $\bz_e=\bQ_e\bx$. Substitution in~\eqref{eq:local}
for every $\bx$ gives~\eqref{eq:flow} with
$\bL_e=\bP_e\bQ_e$ and $\rank\bL_e\le w_e$.

\subsection{Two bounds on the same communication cost}\label{sec:two-bounds}

In~\eqref{eq:flow} only the signed sums have prescribed values. We
allow limits of these sums while keeping the rank bounds on the
individual terms. Given nonnegative integer capacities
$(w_e)_{e\in\Edges}$, require
\begin{equation}\label{eq:border}
 (\bS_v-\bT_v)_{v\in\V}\in
 \overline{\left\{
  \left(\sum_{e\in\Edges}\eps_{ve}\bL_e\right)_{v\in\V}
  : \bL_e\in\End(\HH),\ \rank\bL_e\le w_e\ \text{for all }e
 \right\}} .
\end{equation}
The bar denotes Zariski closure. Thus every polynomial identity in
the vertex matrices that holds for all the indicated sums must hold
at the target tuple. Only the sums are subject to this condition.
In a one-parameter family, for example, poles of individual edge
matrices may cancel at a vertex.

The first theorem bounds the total cost even with this relaxation.
Since every protocol gives~\eqref{eq:flow}, the same lower bound holds
for linear protocols, regardless of the number of rounds.

\begin{theorem}[Linear communication]\label{thm:communication}
There is a universal constant $c>0$ such that for all sufficiently large
$n$ and every $b\ge1$, any capacities satisfying~\eqref{eq:border} obey
\begin{equation}\label{eq:cost}
    \sum_{e\in\Edges} w_e
    \ge c\,n^2b\,\frac{\sqrt{\log n}}{\log(2d)}.
\end{equation}
\end{theorem}
We prove this theorem in \proofat{proof:communication}{sec:tensor-proof}.

To compare the cost with the sum over edges in~\eqref{eq:poincare},
give every edge the same capacity $m$. Define
\begin{equation}\label{eq:capacity}
  \cG(G)=\inf\{m/b : m,b\text{ are positive integers and }
       \eqref{eq:border}\text{ holds with }w_e=m\text{ for every }e\}.
\end{equation}
This number is finite, since one can send each message along a path
from its source to its destination. Our second theorem realizes the
ratio in~\eqref{eq:capacity} by a configuration of points.

\begin{theorem}[From communication to geometry]\label{thm:bridge}
For every connected $G$ as above there are a separable Hadamard space
$\X_G$ and points $(x_i)_{i\in\V}$ in $\X_G$ such that
\begin{equation}\label{eq:bridge}
   \sum_{ij\in\Edges}\dist(x_i,x_j)^2=1,\qquad
   \sum_{i,j\in\V}\dist(x_i,x_j)^2=\cG(G).
\end{equation}
\end{theorem}
The proof begins in \proofat{proof:bridge}{sec:bridge-proof}.
Closure lets us set the off-diagonal block of a triangular matrix
to zero by scaling. This gives the rank inequality needed to construct
$\X_G$.

\paragraph{Why cuts do not suffice.}
For $\varnothing\ne\mathcal U\subsetneq\V$ let $\partial\mathcal U$
be the multiset of edges with one endpoint in $\mathcal U$ and the other
outside, and put $u=|\mathcal U|$. Summing~\eqref{eq:flow} over
$\mathcal U$ cancels all internal edges. The projection difference
keeps precisely the coordinates with one index in $\mathcal U$, so
\begin{equation}\label{eq:cut}
  2bu(n-u)
    =\rank\left(\sum_{v\in\mathcal U}(\bS_v-\bT_v)\right)
    \le\sum_{e\in\partial\mathcal U}w_e .
\end{equation}
The inequality persists in~\eqref{eq:border} since vanishing minors
express the rank bound. To compare this with a two-point configuration, test~\eqref{eq:poincare}
on the indicator of $\mathcal U$ to obtain
\[
 \frac{2u(n-u)}{n^2}\le
 \gamma(G,\R)\,\frac{2|\partial\mathcal U|}{nd}.
\]
Consequently $w_e=\lceil 2bn\gamma(G,\R)/d\rceil$ passes
\emph{every} test~\eqref{eq:cut}. On a classical expander sequence the
sum of these capacities is $O(n^2b)$. Theorem~\ref{thm:communication}
requires $\Omega(n^2b\sqrt{\log n})$ for the simultaneous demands.
For uniform capacities, Theorem~\ref{thm:bridge} realizes the optimal
ratio $m/b$ in the relaxation by a single configuration of points.

\subsection{Proof of the main theorem}\label{sec:main-proof}

Theorems~\ref{thm:communication} and~\ref{thm:bridge} already give a
bound that grows with $n$ for bounded $d$. To get the logarithmic
bound, we use the following consequence of the zigzag construction.

\begin{proposition}\label{prop:boost}
Let $\Y$ be a Hadamard space with at least two points. If no sequence
of bounded-degree regular graphs of growing order is an expander
with respect to $\Y$, then every $d$-regular graph $G$ on $n\ge2$
vertices satisfies
$\gamma(G,\Y)\ge c\log n/\log(2d)$ for a universal constant $c>0$.
\end{proposition}
We prove this proposition in \proofat{proof:boost}{sec:iteration}.

\phantomsection\label{proof:main}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take one representative $G$ of each isomorphism class of finite connected
regular multigraphs on at least two vertices. In each space $\X_G$ from
Theorem~\ref{thm:bridge} fix a point $o_G$. To use all configurations
in a single space, take the $\ell^2$ product
\[
   \X=\left\{(y_G)_G\in\prod_G\X_G:
       \sum_G\dist(y_G,o_G)^2<\infty\right\},\qquad
   \dist(y,z)^2=\sum_G\dist(y_G,z_G)^2 .
\]

The product is complete. Indeed, a Cauchy sequence converges in each
coordinate, and passing to the limit on finite sets of coordinates
gives the same Cauchy bound for the distance to the limit tuple.
The product is separable since there are countably many factors and
tuples from countable dense sets with finite support are dense.
Coordinatewise geodesics have constant speed and satisfy~\eqref{eq:cat}
by summation. Thus $\X$ is Hadamard, and fixing all other coordinates
at their base points embeds each $\X_G$ isometrically.

\Needspace{12\baselineskip}
For a connected $G$, use the points from~\eqref{eq:bridge} in this copy
of $\X_G$. Each nonloop edge contributes twice to the directed sum,
and loops contribute zero. The ratio of the two averages is therefore
\begin{equation}\label{eq:ratio}
   \gamma(G,\X)\ \ge\ \frac{\cG(G)/n^2}{2/(nd)}
       =\frac{d}{2n}\cG(G).
\end{equation}
Apply Theorem~\ref{thm:communication} to each feasible uniform capacity
$m$ and take the infimum over $m/b$. For sufficiently large $n$,
\[
  \frac{nd}{2}m\ge|\Edges|m
     \ge c n^2 b\,\frac{\sqrt{\log n}}{\log(2d)}
  \quad\Longrightarrow\quad
  \gamma(G,\X)\ge\frac{d}{2n}\cG(G)
     \ge c\,\frac{\sqrt{\log n}}{\log(2d)} .
\]
For a disconnected graph, a nonconstant map that is constant on each
component gives $\gamma(G,\X)=\infty$. The bound thus rules out every
bounded-degree expander sequence in $\X$. Proposition~\ref{prop:boost}
now gives~\eqref{eq:main} for all $n\ge2$.
\end{proof}

\section{A communication lower bound from tensor geometry}\label{sec:tensors}

In this section, we prove Theorem~\ref{thm:communication}.
The cut bounds~\eqref{eq:cut} count messages with endpoints on
opposite sides of a partition. To test many demands together, we use
two transpositions to compute parallel Fourier transforms. Free local
mixing forces us to count entire blocks of coordinates as single
inputs to a vertex.

\subsection{From transposition to a Fourier transform}\label{sec:tensor-proof}

We use systems of linear equations with input $\bx$, state $\bz$,
and output $\by$ of the form
\begin{equation}\label{eq:system}
   \bz=\bC\bz+\bE\bx,\qquad \by=\bR\bz .
\end{equation}
All matrices are over $\K$, and $\bI-\bC$ must be invertible. Thus the
system may have feedback, but it has a unique state for each input.
Its \emph{transfer matrix} is $\bM=\bR(\bI-\bC)^{-1}\bE$.
The size $\ell$ of the system is the number of scalar state coordinates.
Partition each of $\bx,\bz,\by$ into blocks. We say that a state block
reads an input or state block if the corresponding block of
$[\,\bE\ \bC\,]$ is nonzero. We use the same convention for $\bR$
and the output blocks. The state blocks may have different sizes.

Let $a$ be the odd integer in $\{n-1,n\}$. Since $a$ is odd,
the polynomial $x^a-1$ has $a$ distinct roots in $\K$. They form
a finite subgroup of $\K^\times$, hence a cyclic group. Fix a
generator $\omega$.
Let $\bF=(\omega^{ij})_{0\le i,j<a}$ be the Fourier matrix of the cyclic
group of order $a$. We use two copies of a system for transposition
to implement $\bF$ on each of $nb$ coordinates.

\begin{lemma}\label{lem:transpose}
If~\eqref{eq:border} holds with total cost $w$, then
$\bF\otimes\bI_{nb}$ belongs to the Zariski closure of transfer matrices
of systems of size at most $2w+3n^2b$. There are $a$ input and $a$
output blocks of width $nb$. Each state block reads at most $d+2$
blocks, and each output block reads one state block.
\end{lemma}
We prove the lemma in \proofat{proof:transpose}{sec:transpose}.

Feedback may allow even a small system to depend on every input.
To limit how far a dependency can travel, we give each coordinate $p$
copies and apply a nilpotent shift to the copies. The change in the
transfer matrix costs at most one unit of rank per scalar state.

\begin{lemma}\label{lem:time}
Suppose $\bM$ is a transfer matrix as in~\eqref{eq:system}, with
$\ell$ scalar states. Each state block reads at most $q\ge2$ blocks,
and each output block reads one state block. For every integer $p\ge1$,
$\bM\otimes\bI_p$ belongs to the Zariski closure of sums $\bW+\bN$ with
$\rank\bW\le\ell$ and at most $q^p$ nonzero blocks in each block row
of $\bN$. Each input and output block includes all its $p$ copies.
\end{lemma}
The proof in \proofat{proof:time}{sec:time} adapts the time expansion
of OpenAI~\cite[Lemma~3.3]{Fourier} to blocks of arbitrary widths.

\Needspace{11\baselineskip}
The next lemma is where tensor geometry enters. Its bound is independent
of the block width $k$, even though a nonzero block can be an arbitrary
$k$-by-$k$ matrix.

\begin{lemma}\label{lem:sparse}
There is a universal constant $\eta>0$ with the following property.
Let $a$ be sufficiently large and odd, and let $k,r\ge1$ be integers.
Suppose $\bF\otimes\bI_k$ is in the Zariski closure of sums $\bW+\bN$
with $\rank\bW\le\eta ak$ and at most $r$ nonzero $k$-by-$k$ blocks
in each block row of $\bN$. Then $\log(r+1)=\Omega(\sqrt{\log a})$
with a universal implicit constant.
\end{lemma}
We prove the lemma in \proofat{proof:sparse}{sec:price}.

\phantomsection\label{proof:communication}
\begin{proof}[Proof of Theorem~\ref{thm:communication}]
The singleton cuts in~\eqref{eq:cut} first give a bound that will
absorb the cost of storing the inputs. Indeed,
\[
  2w=\sum_{v\in\V}\sum_{e\ni v}w_e\ge 2n(n-1)b.
\]

We choose the number of copies so that the rank allowed by
Lemma~\ref{lem:time} is at most the fraction $\eta$ in Lemma~\ref{lem:sparse}.
With $a$ as above, set
\[
   \ell=2w+3n^2b,\qquad
   p=\left\lceil\frac{\ell}{\eta anb}\right\rceil,\qquad k=nbp .
\]
For each transfer matrix $\bM$ in Lemma~\ref{lem:transpose},
Lemma~\ref{lem:time} puts $\bM\otimes\bI_p$ in the closure
of sums with rank bound $\ell\le\eta ak$ and at most $(d+2)^p$
nonzero blocks per block row. The map $\bM\mapsto\bM\otimes\bI_p$
is linear, so this closed condition passes to $\bF\otimes\bI_k$.
Lemma~\ref{lem:sparse} and $w\ge n(n-1)b$ now give
\[
 \sqrt{\log n}\lesssim\log(1+(d+2)^p)
   \lesssim p\log(2d)
   \lesssim \frac{w}{n^2b}\log(2d),
\]
which proves~\eqref{eq:cost}.
\end{proof}

\subsection{Local systems at a point of the closure}\label{sec:transpose}

Individual edge matrices need not converge in~\eqref{eq:border}.
Instead we record the subspace spanned by the edge contributions.
A minor that is nonzero at the limiting subspace will let us solve for
the output both there and on a neighborhood.

\phantomsection\label{proof:transpose}
\begin{proof}[Proof of Lemma~\ref{lem:transpose}]
Let $\bS,\bT:\HH\to\HH^\V$ stack the projections $\bS_v,\bT_v$,
respectively, and let $\bJ:\HH^\V\to\HH$ sum the vertex components.
Before closure, factor $\bL_e=\bP_e\bQ_e$ through $\K^{w_e}$.
With $\bB_{ve}=\eps_{ve}\bP_e$ and $\bQ$ the vertical stack of the
$\bQ_e$, we have
\[
   \bJ\bS=\bJ\bT=\bI_h,\qquad \bJ\bB=0,\qquad
   (\bB\bQ)_v=\sum_{e\in\Edges}\eps_{ve}\bL_e .
\]

\paragraph{A subspace at the target.}
Group the possible factorizations by $s=\rank\bB$ and a set
$\mathcal I$ of columns forming a basis of $\im\bB$. Closure commutes
with finite unions, so for some fixed $s,\mathcal I$ the closure of
the products still contains $\bS-\bT$.
For these choices record the pairs
\[
   (\bB\bQ,\UU),\qquad \UU=\im\bB\in\Gr(s,\ker\bJ),
\]
where $\Gr(s,\ker\bJ)$ is the Grassmannian of $s$-dimensional subspaces
of $\ker\bJ$. Projection from the product with a projective variety
takes closed sets to closed sets~\cite[Lemma~29.44.5]{Stacks}.
Since the Grassmannian is projective, projecting the closure of the pairs
gives a closed set containing $\bS-\bT$. Hence the closure contains a
pair $(\bS-\bT,\UU_0)$. The condition $\im\bM\subseteq\UU$ on a pair
$(\bM,\UU)$ is closed, as one sees by adjoining the columns of $\bM$
to a basis of $\UU$ on each coordinate chart and testing rank at most $s$.
It follows that $\im(\bS-\bT)\subseteq\UU_0$.

\paragraph{Recovering the output.}
Every $\UU\subseteq\ker\bJ$ meets $\im\bT$ only at zero because
$\bJ\bT=\bI_h$. Choose a projection $\bD$ onto $s+h$ coordinate
positions that is invertible on $\UU_0\oplus\im\bT$. The same minor
stays nonzero on an open neighborhood of $\UU_0$. For $\UU$ in this
neighborhood define $\bM(\UU)\bx=\by$ by solving
\begin{equation}\label{eq:recover}
   \bD\bS\bx=\bD(\bu+\bT\by),\qquad \bu\in\UU,\quad \by\in\HH .
\end{equation}
For a basis matrix $\bU$ of $\UU$ in a coordinate chart, this gives
\[
 \bM(\UU)=[\,0\ \bI_h\,]\big(\bD[\,\bU\ \bT\,]\big)^{-1}\bD\bS .
\]
The inverse exists on the chosen neighborhood, so $\bM$ is regular
there. At $\UU_0$, the pair $\bu=(\bS-\bT)\bx$, $\by=\bx$ solves
\eqref{eq:recover}. Thus $\bM(\UU_0)=\bI_h$. Intersecting with the
open neighborhood preserves the target in the closure, and continuity
puts $\bI_h$ in the closure of the original transfers $\bM(\im\bB)$.

Taking $\bU=\bB_{\mathcal I}$, the selected columns of $\bB$, gives
the square system
\[
  \bD[\,\bB_{\mathcal I}\ \bT\,]\binom{\bz}{\by}=\bD\bS\bx,
  \qquad \bz\in\K^s,\quad\by\in\HH .
\]
Each row at $v$ uses only local inputs, local outputs, and coordinates on incident
edges. A nonzero term of the determinant pairs each unknown with a row
in which it has nonzero coefficient. Assign it to the vertex of that row.
An output stays at its destination, and each edge coordinate goes to
one of its endpoints. Solve each row for its paired unknown and group
the unknowns by vertex. This gives~\eqref{eq:system} with $s+h$ scalar
states. Each vertex reads its own input block, its own state block, and
at most $d$ neighboring state blocks. The output is read from its own
state block.

\paragraph{Two transpositions.}
A transfer of $\bI_h$ keeps each entry $(u,j)$ unchanged but moves
it from vertex $u$ to vertex $j$. Index the first $a$ vertices by
$0,\ldots,a-1$ and set any remaining input row to zero. Between
the two transfers, vertex $j$ forms its new row
$\bx'_{ji}=\sum_{u=0}^{a-1}\omega^{iu}\by_{uj}$ for $0\le i<a$,
with any remaining entry zero. At the identity transfer the output
at $i$ is
\[
  (\by'_{ji})_{j\in\V}
    =(\bx'_{ji})_{j\in\V}
    =\sum_{u=0}^{a-1}\omega^{iu}(\bx_{uj})_{j\in\V} .
\]
This is row $i$ of the result of applying $\bF\otimes\bI_{nb}$.

Running the two systems with this intermediate map is polynomial in
the transfer matrix. Its value at $\bI_h$ thus lies in the closure
of the resulting transfers. Count the intermediate rows as $h$ further
state coordinates, one block at each vertex. The three systems can be
solved in order, so the combined system has a unique solution.
Its size is $2s+3h\le 2w+3h$ since $\bB$ has $w$ columns. The bound of
$d+2$ on the number of blocks read is unchanged.
\end{proof}

\subsection{Limiting the number of input blocks}\label{sec:time}

The local systems just constructed may contain feedback. We compare
two shifts that differ in one column. One keeps the desired transform
on the diagonal, and the other makes all paths through $p$ states
vanish.

\phantomsection\label{proof:time}
\begin{proof}[Proof of Lemma~\ref{lem:time}]
Let $\be_1,\ldots,\be_p$ be the standard basis of $\K^p$. Let
$\bD\be_i=\be_{i+1}$ for $i<p$ and $\bD\be_p=0$. Put $\bJ=\bI_p+\bD$.
The ordered list $\be_1,\bJ\be_1,\ldots,\bJ^{p-1}\be_1$ is a basis,
since its $i$th vector ends at coordinate $i$ with coefficient one.
In this basis replace the last column of $\bJ$ by zero to obtain
$\bJ_0$. Then $\bJ_0^p=0$ and $\rank(\bJ-\bJ_0)=1$.

For each $\bL\in\{\bJ,\bJ_0\}$, give every coordinate $p$ time indices
and apply $\bL$ after each state update in~\eqref{eq:system}.
The input-to-state matrix $\bV_{\bL}$ solves
\[
   (\bI-\bC\otimes\bL)\bV_{\bL}=\bE\otimes\bL .
\]
For $\bJ$ the system is lower triangular in time with invertible diagonal
blocks $\bI-\bC$. For $\bJ_0$ the matrix $\bC\otimes\bJ_0$ is nilpotent.
Subtracting the two equations gives
\[
   (\bI-\bC\otimes\bJ)(\bV_{\bJ}-\bV_{\bJ_0})
    =\big(\bI_\ell\otimes(\bJ-\bJ_0)\big)
      \big((\bC\otimes\bI_p)\bV_{\bJ_0}+\bE\otimes\bI_p\big).
\]
Invertibility on the left bounds the change in the output by
\[
   \rank\big((\bR\otimes\bI_p)(\bV_{\bJ}-\bV_{\bJ_0})\big)
   \le \ell\,\rank(\bJ-\bJ_0)=\ell .
\]

For $\bJ_0$ the finite expansion is
$\bV_{\bJ_0}=\sum_{j=0}^{p-1}\bC^j\bE\otimes\bJ_0^{j+1}$.
Each path reaching $p$ states has zero contribution. Starting from the
one state block read by an output, expand its dependencies back to inputs,
with at most $q$ choices at each step. Each branch stops at an input or
after $p$ steps. The resulting tree has at most $q^p$ leaves. This bounds
the number of input blocks for the entire output block, since all
coordinates use the same tree.

For $\bJ$, let $\bM_{ij}$ denote the output block from time $j$ to
time $i$. Lower triangularity gives $\bM_{ij}=0$ for $i<j$ and
$\bM_{ii}=\bM$. For $t\ne0$, scale output time $i$ by $t^i$ and
input time $j$ by $t^{-j}$ in both systems. The scaled $\bJ$ output is
\[
  \diag(\bM,\ldots,\bM)+
       \sum_{i>j}t^{i-j}(\be_i\be_j^{\mathsf T})\otimes\bM_{ij}.
\]
Scaling preserves the rank of the difference and the zero blocks of
the $\bJ_0$ output. Setting $t=0$ in the displayed polynomial and
regrouping by coordinate therefore puts $\bM\otimes\bI_p$ in the
claimed closure.
\end{proof}

\subsection{A tensor estimate independent of the block width}\label{sec:price}

The preceding reduction leaves two possible ways to compute the
Fourier transform cheaply. A matrix of small rank may use every input,
and a matrix with few nonzero blocks may mix all $k$ coordinates
inside a block. To control both with one tensor, we separate a column's
block index from its position inside the block.

\paragraph{The tensor results we use.}
Assign each factor of a tensor product of finite-dimensional vector
spaces over $\K$ to a site in the Euclidean plane. Group the factors
at each site. A local operation is a linear map on the tensor product at a single
site. In particular, two factors at that site can be contracted.
For a finite set $\mathcal S$ of at least two distinct sites let
$\delta(\mathcal S)$ be half the perimeter of its convex hull, with
the length of the segment used for two sites.

We use the following parts of OpenAI~\cite[Theorem~2.1 and
equation~(2.2)]{Fourier}, based on the construction in~\cite{Geometry}.
There is a compatible family of nonnegative tensor values
$\Phi_{\mathcal S}$ with $\Phi_{\mathcal S}(0)=0$. For a nonzero
tensor $\bT$ its \emph{price} is
$\delta(\mathcal S)\log\Phi_{\mathcal S}(\bT)$.
\begin{enumerate}[label=(\roman*)]
\item At fixed sites, the value is multiplicative under tensor products
grouped by site and subadditive under ordinary sums. Local operations
cannot increase the value. In each fixed format the sets
$\{\bT:\Phi_{\mathcal S}(\bT)\le u\}$ are Zariski closed for $u\ge0$.
\item Adding a one-dimensional factor at a new site preserves the
price. Thus products of tensors on different sets of sites can be
formed on their union by adding their prices.
\item Sharing a label of $q$ possible values at a set of sites
$\mathcal S$ means using the tensor
$\sum_{i=1}^q\bigotimes_{P\in\mathcal S}\be_i^{P}$, where the superscript
specifies the site of a standard basis vector. Its price is
$\delta(\mathcal S)\log q$.
\end{enumerate}

For $z=3/\sqrt{\log a}$, use the sites
\[
   O=(0,0),\qquad A=(-1/2,z/2),\qquad B=(-1/2,-z/2).
\]
Write $s=|OA|=\sqrt{1+z^2}/2$ and
$\delta=\delta(\{O,A,B\})=s+z/2$. For a matrix $\bM$ with $2a$ column
blocks of width $k$, write $\bm_{jt}$ for column $t$ of block $j$.
Define the tensor and its value by
\begin{equation}\label{eq:tensor}
  \fun T_k(\bM)=
      \sum_{j=1}^{2a}\sum_{t=1}^k
      \bm_{jt}^{O}\otimes\be_{j,t}^{A}\otimes\be_j^{B},
  \qquad
  \fun V_k(\bM)=\Phi_{\{O,A,B\}}(\fun T_k(\bM)).
\end{equation}
Here $A$ records both indices $(j,t)$, while $B$ needs only the block
index $j$. In the case $k=1$, the estimate of
OpenAI~\cite[Lemma~3.1]{Fourier} with the identity projection gives
\begin{equation}\label{eq:fourier-value}
   \fun V_1([\,\bI_a\ \bF\,])\ge 1.8a
\end{equation}
for all sufficiently large odd $a$. Indeed, $\bF$ is the symmetric
character table of the cyclic group of order $a$ over $\K$, and $a$
is invertible in $\K$. The placement in~\eqref{eq:tensor} for $k=1$
is the left triangle in that lemma.

\Needspace{5\baselineskip}
\phantomsection\label{proof:sparse}
\begin{proof}[Proof of Lemma~\ref{lem:sparse}]
Take $\eta=2^{-100}$ and append the matrix under consideration to
the identity as in~\eqref{eq:fourier-value}. The same factor
$k^{s/\delta}$ will occur in each of the following three estimates.

\paragraph{The Fourier transform.}
For $\bU=[\,\bI_a\ \bF\,]$, grouping factors by site gives
\[
  \fun T_k(\bU\otimes\bI_k)=
    \fun T_1(\bU)\otimes
       \left(\sum_{t=1}^k\be_t^O\otimes\be_t^A\right).
\]
The extra label has price $s\log k$. Multiplicativity and
\eqref{eq:fourier-value} therefore give
\begin{equation}\label{eq:target}
  \fun V_k(\bU\otimes\bI_k)\ge 1.8a\, k^{s/\delta}.
\end{equation}

\paragraph{Few nonzero blocks.}
Let $\bN$ have at most $r$ nonzero blocks per block row and put
$\bP=[\,\bI_{ak}\ \bN\,]$. Fix a block row $i$, and let $\mathcal J_i$
be the set of column blocks $j$ for which $\bP_{ij}\ne0$.
To form its contribution to~\eqref{eq:tensor}, share a row coordinate
$u\in\{1,\ldots,k\}$ between $O,A$ and a block index $j\in\mathcal J_i$
between $A,B$. At $O$ send $\be_u$ to $\be_{i,u}$, and at $B$ keep
$\be_j$. At $A$ use the linear map
\[
    \be_u\otimes\be_j\longmapsto
         \sum_{t=1}^k(\bP_{ij})_{ut}\be_{j,t}.
\]
For fixed $j,t$ the coefficient vector at $O$ is exactly column $t$ of
$\bP_{ij}$ supported on block row $i$. The two labels cost at most
$s\log k+z\log(r+1)$ in total. Adding the values of the $a$ contributions
bounds
\begin{equation}\label{eq:blocks}
   \fun V_k(\bP)\le a\, k^{s/\delta}(r+1)^{z/\delta}.
\end{equation}

\paragraph{The low-rank term.}
Let $\bW$ have rank $\ell\le 2^{-100}ak$. If $\ell>0$, write
$[\,0\ \bW\,]=\bX\bY$ with $\ell$ columns in $\bX$.
We must specify a column $(j,t)$ and provide its $\ell$ coefficients
in this factorization. Place an extra site $P$ halfway from $A$ to $O$.
Share $j$ among $P,A,B$, share $t$ between $A,P$, and share
$u\in\{1,\ldots,\ell\}$ between $P,O$. At $P$ apply the linear functional
\[
    \be_j\otimes\be_t\otimes\be_u\longmapsto \bY_{u,(j,t)} .
\]
At $O$ take $\be_u$ to $\bX\be_u$. Keeping $\be_{j,t}$ at $A$ and
$\be_j$ at $B$ gives precisely $\fun T_k([\,0\ \bW\,])$ since the
sum over $u$ reconstructs the column. Figure~\ref{fig:labels} shows
how the two constructions account for the block width.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \foreach \x in {0,6.6}{
    \begin{scope}[xshift=\x cm]
      \coordinate (A) at (0,1.0);
      \coordinate (B) at (0,-1.0);
      \coordinate (O) at (4,0);
      \coordinate (P) at (2,.5);
      \draw[gray,dashed] (B)--(O);
      \ifdim\x pt=0pt
        \draw[line width=.95pt] (A)--node[above,sloped] {$k$} (O);
        \draw[line width=.95pt] (A)--node[left=3pt] {$|\mathcal J_i|$} (B);
      \else
        \filldraw[fill=black!9,draw=black!65] (A)--(B)--(P)--cycle;
        \node at (.64,.13) {$2a$};
        \draw[line width=.95pt] (A)--node[above,sloped] {$k$} (P)
                                --node[above,sloped] {$\ell$} (O);
        \fill (P) circle (1.7pt) node[above=3pt] {$P$};
      \fi
      \fill (A) circle (1.7pt) node[left=2pt] {$A$};
      \fill (B) circle (1.7pt) node[left=2pt] {$B$};
      \fill (O) circle (1.7pt) node[right=2pt] {$O$};
    \end{scope}
  }
\end{tikzpicture}
\caption{The labels for one block row (left) and the rank-$\ell$ term
(right). Each number counts the choices for a label shared along a
segment or, for the block index on the right, across the shaded triangle.
Splitting $AO$ at $P$ keeps the coefficient of $\log k$ equal to $|AO|$
when $\ell$ is bounded by a constant times $ak$.}
\label{fig:labels}
\end{figure}

Write $\tau=\delta(\{P,A,B\})$. The two segments $AP$ and $PO$ have
length $s/2$ each. Substituting the rank bound therefore gives exactly
$s\log k$ as the total term involving the width.
\begin{align*}
  \delta\log\fun V_k([\,0\ \bW\,])
    &\le \tau\log(2a)+\tfrac s2\log k+\tfrac s2\log\ell\\
    &\le \delta\log a+s\log k+
             (\tau+s/2-\delta)\log a+\tau-50s .
\end{align*}
Since $|PB|=\sqrt{1+9z^2}/4$, we have
\[
   \tau+s/2-\delta
   =\frac{\sqrt{1+9z^2}-\sqrt{1+z^2}}{8}\le z^2/2 .
\]
Thus the last three terms together are at most $9/2+\tau-50s$.
As $a$ grows, $\tau\to1/4$ and $s,\delta\to1/2$, so this is less than
$\delta\log(0.01)$ for all sufficiently large $a$. It follows that
$\fun V_k([\,0\ \bW\,])\le 0.01a\,k^{s/\delta}$, also when $\ell=0$.

\paragraph{Comparison.}
By linearity of $\fun T_k$ and subadditivity of the value,
\eqref{eq:blocks} and the low-rank estimate give
\[
  \fun V_k([\,\bI_{ak}\ \bW+\bN\,])
       \le a\,k^{s/\delta}\big((r+1)^{z/\delta}+0.01\big).
\]
This bound holds on the Zariski closure of the sums, since the tensor
depends affinely on the sum and the sublevel set is closed.
At $\bF\otimes\bI_k$, comparison with~\eqref{eq:target} cancels the
entire width factor and gives
$\log(r+1)\ge(\delta/z)\log(1.79)=\Omega(\sqrt{\log a})$.
\end{proof}

\section{From communication to matrix ranks}\label{sec:duality}

Theorem~\ref{thm:communication} bounds the cost of simultaneous
demands. To use it in~\eqref{eq:poincare} we need one number for
each pair of vertices, with prescribed sums over the edges and over
all pairs. In this section, we obtain these numbers as ranks.
Section~\ref{sec:geometry} then realizes them as squared distances.

\subsection{A matrix for the edges and a matrix for the demand}\label{sec:pencils}

Fix a vertex $o\in\V$. Introduce one formal variable $\lambda_v$ for
each $v\in\V\setminus\{o\}$ and put $\lambda_o=0$. Write
$a_{ij}=\lambda_i-\lambda_j$. Keep the orientation of each nonloop
edge from Section~\ref{sec:model}, and define
\[
    \PL=\diag(a_{ij}:ij\in\Edges),\qquad
    \PD=\diag(a_{ij}:(i,j)\in\V^2).
\]
Both are matrices of homogeneous linear forms over $\K$. We will also
use rectangular matrices of these forms. For two such matrices write
$\bP\succeq\bQ$ if
\begin{equation}\label{eq:degeneration}
     \bQ\in\overline{\{\bU\bP\bV:
       \bU,\bV\text{ are constant matrices over }\K
       \text{ of the required sizes}\}} .
\end{equation}
The closure is taken in the space of coefficient tuples of the size
of $\bQ$. This relation is transitive. Indeed, if $\bP\succeq\bQ$,
the map $\bM\mapsto\bU\bM\bV$ is continuous for any fixed compatible
$\bU,\bV$. It sends multiples of $\bP$ to multiples of $\bP$, so
$\bP\succeq\bU\bQ\bV$. The set of matrices of each size dominated by
$\bP$ is closed, giving transitivity. The relation also respects direct
sums by taking the closure in one summand at a time.

Let $\bP^{\oplus m}$ denote the direct sum of $m$ copies of $\bP$.
The communication problem takes the form
\begin{equation}\label{eq:direct}
  \cG(G)=\inf\{m/b:\PL^{\oplus m}\succeq\PD^{\oplus b},\
                                      m,b\in\mathbb Z_{\ge1}\}.
\end{equation}
To see the correspondence, recall $h=n^2b$ and group the copies
by edge on the left and by ordered pair on the right. Before taking
closures, the two coefficient expansions are
\begin{align*}
 \bU\PL^{\oplus m}\bV
   &=\sum_{e=ij\in\Edges}(\lambda_i-\lambda_j)\bU_e\bV_e
     =\sum_{v\ne o}\lambda_v\sum_{e\in\Edges}\eps_{ve}\bU_e\bV_e,\\
 \PD^{\oplus b}
   &=\diag\big((\lambda_i-\lambda_j)\bI_b:(i,j)\in\V^2\big)
     =\sum_{v\ne o}\lambda_v(\bS_v-\bT_v).
\end{align*}
Here $\bU_e\in\K^{h\times m}$ and $\bV_e\in\K^{m\times h}$ vary
independently, so their products range over all $\bL_e$ of rank at
most $m$. For either coefficient tuple $(\bM_v)_{v\in\V}$ the missing
component is $\bM_o=-\sum_{v\ne o}\bM_v$. Deleting it is a linear
isomorphism on tuples summing to zero. Comparing coefficients thus
gives~\eqref{eq:border} even after closure.

If a function $\fun f$ adds on direct sums and decreases weakly
under~\eqref{eq:degeneration}, then
\[
  \PL^{\oplus m}\succeq\PD^{\oplus b}
  \quad\Longrightarrow\quad m\fun f(\PL)\ge b\fun f(\PD).
\]
After normalizing $\fun f(\PL)=1$, every such function gives a lower
bound on $\cG(G)$. The point of duality is to attain equality.

\begin{lemma}\label{lem:dual}
There is a nonnegative real-valued function $\fun f$ on all matrices
of homogeneous linear forms over $\K$ in the variables above such that
\begin{align*}
   \fun f(\bP\oplus\bQ)&=\fun f(\bP)+\fun f(\bQ),&
   \bP\succeq\bQ&\ \Longrightarrow\ \fun f(\bP)\ge\fun f(\bQ),\\
   \fun f(\PL)&=1,& \fun f(\PD)&=\cG(G).
\end{align*}
\end{lemma}
We prove the lemma in \proofat{proof:dual}{sec:dual-proof}.

\subsection{Realizing the dual values as ranks}\label{sec:bridge-proof}

To interpret a difference $a_{ij}$ as a distance, we will compare the
equations $y=\lambda_i x$ and $y=\lambda_j x$. These equations have
constant coefficients as well as linear forms. We therefore put the
variables in a ring in which multiplication keeps only the constant
and linear terms.

Let $\LL$ be the $\F_2$-space with basis $(\lambda_v)_{v\ne o}$. Define
a finite commutative ring $R$ by
\begin{equation}\label{eq:ring}
  R=\F_2\oplus\LL,\qquad
  (a,u)(b,v)=(ab,av+bu).
\end{equation}
We identify $\LL$ with the ideal $0\oplus\LL$, so $\LL^2=0$.
The forms in $\LL$ have binary coefficients, which suffice for all
vertex differences $a_{ij}$ and both diagonal matrices. A \emph{Sylvester matrix rank function} on $R$ is a nonnegative
real-valued function $\rho$ on all finite rectangular matrices over
$R$ with $\rho(0)=0$, $\rho([1])=1$, and
\begin{equation}\label{eq:sylvester}
\begin{aligned}
 \rho(\bX\oplus\bY)&=\rho(\bX)+\rho(\bY),\qquad
 \rho(\bX\bY)\le\min\{\rho(\bX),\rho(\bY)\},\\
 \rho\begin{pmatrix}\bX&\bU\\0&\bY\end{pmatrix}
      &\ge \rho(\bX)+\rho(\bY)
\end{aligned}
\end{equation}
whenever the indicated matrices are defined
\cite[Definition~2.7]{HL}. We regard a ring element as a one-by-one
matrix when taking its rank. Multiplication by invertible matrices
preserves $\rho$, by the product inequality in both directions.

\Needspace{8\baselineskip}
We first extend the dual function to $R$, then realize the resulting
ranks by measuring intersections of solution sets.

\begin{lemma}\label{lem:ring}
For $\fun f$ from Lemma~\ref{lem:dual}, there is a Sylvester matrix
rank function $\rho$ on $R$ such that $2\rho(u)=\fun f(u)$ for every
$u\in\LL$.
\end{lemma}
We prove the lemma in \proofat{proof:ring}{sec:ring-proof}.

\begin{lemma}\label{lem:metric}
For every Sylvester matrix rank function $\rho$ on $R$ there exist a
separable Hadamard space $\X_G$ and points $(x_i)_{i\in\V}$ in it
such that $\dist(x_i,x_j)^2=2\rho(\lambda_i-\lambda_j)$ for all
$i,j\in\V$.
\end{lemma}
We prove the lemma in \proofat{proof:metric}{sec:metric-proof}.

\phantomsection\label{proof:bridge}
\begin{proof}[Proof of Theorem~\ref{thm:bridge}]
Apply Lemma~\ref{lem:ring} to the function from Lemma~\ref{lem:dual}.
The points in Lemma~\ref{lem:metric} have squared distances
$2\rho(a_{ij})=\fun f(a_{ij})$. Since $\fun f$ adds on direct sums,
\[
   \sum_{ij\in\Edges}\dist(x_i,x_j)^2=\fun f(\PL)=1,\qquad
   \sum_{i,j\in\V}\dist(x_i,x_j)^2=\fun f(\PD)=\cG(G).\qedhere
\]
\end{proof}

\subsection{Duality for the minimum capacity}\label{sec:dual-proof}

If every normalized function gave a bound below a fixed rational
$t<\cG(G)$, compactness would yield a finite set of incompatible
constraints. We use these constraints to produce a conversion of
cost less than $t$, up to one extra summand that can be reused.

\phantomsection\label{proof:dual}
\begin{proof}[Proof of Lemma~\ref{lem:dual}]
First impose additivity, monotonicity, and $\fun f(\PL)=1$.
These constraints are consistent. Substitute field elements for the
variables so that one edge difference is nonzero, take ordinary rank,
and divide by the resulting rank of $\PL$. This works because
substitution is linear in the coefficients and upper bounds on rank
are Zariski closed.

All zero matrices can be obtained from one another, so additivity
forces their value to be zero. Every matrix dominates a zero matrix.
Moreover, a path from $v$ to $o$ expresses $\lambda_v$ as a signed sum
of edge differences. Thus any single row of linear forms can be obtained
from $\PL$ by left multiplication by an all-ones row and right
multiplication by a constant matrix. For a matrix $\bP$ with $u$ rows,
take the direct sum of these $u$ constructions and feed them the same
input. This shows $\PL^{\oplus u}\succeq\bP$. Applying the argument
to columns as well gives, for $\bP$ of size $u$ by $v$,
\begin{equation}\label{eq:dimension}
    0\le\fun f(\bP)\le\min\{u,v\}.
\end{equation}
Each such bound follows from finitely many of the constraints.
Also $m\ge b\fun f(\PD)$ for every conversion in~\eqref{eq:direct},
so $\fun f(\PD)\le\cG(G)$.

For a rational $t<\cG(G)$, add the requirement $\fun f(\PD)\ge t$.
If the constraints are infeasible, some finite subsystem is infeasible
by compactness of the product of the intervals in~\eqref{eq:dimension}.
Indeed, we can replace each interval used in a finite subsystem by
the finitely many constraints implying it.

Write $[\bP]$ for a formal basis vector indexed by $\bP$.
The rational form of Farkas' lemma gives a rational $t'<t$ and a finite
identity
\begin{equation}\label{eq:formal}
 t'[\PL]-[\PD]=
 \sum_i h_i\big([\bX_i]-[\bY_i]\big)
 +\sum_j g_j\big([\bU_j\oplus\bW_j]-[\bU_j]-[\bW_j]\big),
\end{equation}
where $\bX_i\succeq\bY_i$, $h_i\ge0$, and all coefficients are rational.
In fact, combine the inequalities with nonnegative weights and the
equalities with unrestricted weights to get $0$ bounded below by a
positive number. The weight of $\fun f(\PD)\ge t$ is positive since
the other conditions are feasible. Normalize this weight to one.
Then the coefficient of $\fun f(\PL)=1$ is $-t'$ with $t-t'>0$,
which gives~\eqref{eq:formal}. Rational weights suffice since we can
first scale the positive lower bound to one and solve a rational linear
system of equalities and weak inequalities. Evaluating~\eqref{eq:formal}
on the normalized ordinary rank above shows $t'\ge0$.

Clear denominators with $b\ge1$ and put $m=bt'$. Let
$\bX=\bigoplus_i\bX_i^{\oplus bh_i}$ and
$\bY=\bigoplus_i\bY_i^{\oplus bh_i}$. Move negative summands in
\eqref{eq:formal} across the equality and interpret the sums as direct
sums. Each additivity term gives the same matrix on both sides up to
permutations. Their sum is
$\bZ=\bigoplus_j(\bU_j\oplus\bW_j)^{\oplus b|g_j|}$.
Allowing empty sums, we obtain
\[
   \PL^{\oplus m}\oplus\bY\oplus\bZ
     \ \simeq\ \PD^{\oplus b}\oplus\bX\oplus\bZ
     \ \succeq\ \PD^{\oplus b}\oplus\bY\oplus\bZ ,
\]
where $\simeq$ denotes row and column permutations.
The row construction gives $\PL^{\oplus u}\succeq\bY\oplus\bZ$ for
some fixed $u\ge1$. Each conversion returns $\bY\oplus\bZ$ unchanged.
After $k$ uses we can discard it, giving
\[
 \PL^{\oplus(km+u)}\succeq\PD^{\oplus kb}
 \quad\Longrightarrow\quad
 \cG(G)\le\frac{km+u}{kb}\xrightarrow[k\to\infty]{}t'<\cG(G),
\]
a contradiction.

The feasible sets for increasing rational $t$ tending to $\cG(G)$
are nested nonempty compact sets. Their intersection gives the
claimed function.
\end{proof}

\subsection{Extending the rank to the ring}\label{sec:ring-proof}

The function from Lemma~\ref{lem:dual} acts only on linear forms.
To include constant terms, we will apply it after restricting the
input and taking a quotient of the output. We need to bound the loss
in each operation.

Restricting the input of a matrix of linear forms to a subspace of
codimension $t$ lowers its value by at most $t$. In bases adapted to
the subspace, write the matrix as $[\,\bP\ \bQ\,]$ with $t$ columns
in $\bQ$. Adding the outputs of $\bP\oplus\bQ$ gives this matrix, so
\[
   \fun f(\bP)\le\fun f([\,\bP\ \bQ\,])
       \le\fun f(\bP)+\fun f(\bQ)\le\fun f(\bP)+t
\]
by~\eqref{eq:dimension}. Stacking rows gives the same bound for
quotienting the output by a $t$-dimensional subspace.

We also need a lower bound in the other direction for triangular
matrices. For $z\in\K^\times$,
\[
 \begin{pmatrix}z\bI&0\\0&\bI\end{pmatrix}
 \begin{pmatrix}\bP&\bW\\0&\bQ\end{pmatrix}
 \begin{pmatrix}z^{-1}\bI&0\\0&\bI\end{pmatrix}
 =\begin{pmatrix}\bP&z\bW\\0&\bQ\end{pmatrix}.
\]
At $z=0$ the right side is $\bP\oplus\bQ$. This is precisely why we
allowed closure in~\eqref{eq:border}. Lemma~\ref{lem:dual} gives
\begin{equation}\label{eq:triangular}
   \fun f\begin{pmatrix}\bP&\bW\\0&\bQ\end{pmatrix}
        \ge\fun f(\bP)+\fun f(\bQ).
\end{equation}

\phantomsection\label{proof:ring}
\begin{proof}[Proof of Lemma~\ref{lem:ring}]
Write a matrix over $R$ uniquely as $\bX=\bA+\bP$ with $\bA$ over
$\F_2$ and $\bP$ over $\LL$. Suppose $\bA:\F_2^v\to\F_2^u$.
For each coefficient matrix of $\bP$, restrict its input to $\ker\bA$
and project its output to $\coker\bA=\F_2^u/\im\bA$.
Write $\bP_{\bA}$ for the resulting matrix of forms.
A change of bases multiplies it on either side by invertible constant
matrices and hence preserves its value. Define
\begin{equation}\label{eq:rank}
   \rho(\bX)=\rank\bA+\tfrac12\fun f(\bP_{\bA}).
\end{equation}
Zero-dimensional inputs or outputs give value zero. This definition
gives the required values on zero, $[1]$, and $\LL$. It adds on direct
sums because kernels and cokernels do.

\paragraph{Products.}
For $\bY=\bB+\bQ$ of compatible size, the relation $\LL^2=0$ gives
$\bX\bY=\bA\bB+\bA\bQ+\bP\bB$. Write
$\bM=(\bA\bQ+\bP\bB)_{\bA\bB}$.
Project its output from $\coker(\bA\bB)$ to $\coker\bA$. This kills
$\bA\bQ$, and $\bB$ maps $\ker(\bA\bB)$ into $\ker\bA$. The resulting
matrix thus factors through $\bP_{\bA}$. The kernel of the projection
has dimension $\rank\bA-\rank(\bA\bB)$, so
\[
    \fun f(\bM)\le \fun f(\bP_{\bA})+\rank\bA-\rank(\bA\bB).
\]
For the other bound restrict to $\ker\bB$. The term $\bP\bB$
vanishes, and $\bA$ induces a map $\coker\bB\to\coker(\bA\bB)$, so
the restriction factors through $\bQ_{\bB}$. Thus
\[
 \fun f(\bM)\le\fun f(\bQ_{\bB})+\dim\ker(\bA\bB)-\dim\ker\bB
     =\fun f(\bQ_{\bB})+\rank\bB-\rank(\bA\bB).
\]
In~\eqref{eq:rank} these two bounds give
$\rho(\bX\bY)\le\min\{\rho(\bX),\rho(\bY)\}$.

\paragraph{Upper triangular blocks.}
Write the constant and linear parts of the block matrix as
\[
    \bD=\begin{pmatrix}\bA&\bC\\0&\bB\end{pmatrix},
    \qquad
    \bN=\begin{pmatrix}\bP&\bW\\0&\bQ\end{pmatrix}.
\]
The extra rank in the constant part can account for a loss at both
diagonal blocks of the linear part. To count it, let
$\fun g:\ker\bB\to\coker\bA$ send $\by$ to $\bC\by+\im\bA$,
and let $t=\dim\im\fun g$. The projections onto the second coordinate give exact sequences
\[
  0\to\ker\bA\to\ker\bD\to\ker\fun g\to0,
  \qquad
  0\to\frac{\coker\bA}{\im\fun g}\to\coker\bD\to\coker\bB\to0.
\]
Indeed, $\by\in\ker\bB$ lifts to $\ker\bD$ precisely when
$\bA\bx=-\bC\by$ is solvable. In the second sequence each class in
the kernel has a representative $(\bx,0)$, with
$(\bx,0)\in\im\bD$ exactly when $\bx\in\im\bA+\bC(\ker\bB)$.

The first sequence gives $\rank\bD=\rank\bA+\rank\bB+t$.
In bases adapted to the two sequences,
$\bN_{\bD}$ is upper triangular in blocks, since $\bN$ sends inputs
$(\bx,0)$ to outputs with second coordinate zero. Its diagonal blocks
are $\bP_{\bA}$ followed by the quotient by $\im\fun g$, and
$\bQ_{\bB}$ restricted to $\ker\fun g$. Each loses at most $t$ in value.
By~\eqref{eq:triangular},
\[
   \fun f(\bN_{\bD})\ge\fun f(\bP_{\bA})+\fun f(\bQ_{\bB})-2t .
\]
Substituting in~\eqref{eq:rank} cancels the loss against the extra
rank in the constant part,
\[
 \rho(\bD+\bN)\ge \rho(\bA+\bP)+\rho(\bB+\bQ)+t-\tfrac12(2t)
             =\rho(\bX)+\rho(\bY).\qedhere
\]
\end{proof}

\section{From matrix ranks to squared distances}\label{sec:geometry}

In this section, we prove Lemma~\ref{lem:metric}. We now have a
rank $\rho$ with $2\rho(\lambda_i-\lambda_j)=\fun f(\lambda_i-\lambda_j)$.
To make this a squared distance, recall the graph of a linear map
$\bA$ on a finite-dimensional space $\mathcal W$. For two such maps,
\[
   \{(\bx,\bA\bx):\bx\in\mathcal W\}\cap\{(\bx,\bB\bx):\bx\in\mathcal W\}
      =\{(\bx,\bA\bx):\bx\in\ker(\bA-\bB)\},
\]
so each graph loses $\rank(\bA-\bB)$ dimensions in the intersection.
We carry out
this calculation for multiplication by $\lambda_i$ and $\lambda_j$
without assuming that $\rho$ comes from matrices over a field.

\subsection{Solution sets and their dimensions}\label{sec:metric-proof}

For each $R$-module $\mathcal M$, we consider submodules of $\mathcal M^2$
defined by linear equations with auxiliary variables. Specifically, let
$\bA,\bB$ be matrices over $R$ with the same number of rows, with two
columns in $\bA$ and $b\ge0$ columns in $\bB$. They specify the rule
\begin{equation}\label{eq:formula}
   \varphi(\mathcal M)=\{\bx\in\mathcal M^2:
       \text{there exists }\by\in\mathcal M^b
       \text{ with }\bA\bx+\bB\by=0\}.
\end{equation}
These are submodules because $R$ is commutative. We identify two rules
if they give the same submodule for every $\mathcal M$. We write
$\varphi\le\psi$ if containment holds for every $\mathcal M$.
Intersection and submodule sum, taken in each $\mathcal M^2$, define
$\varphi\wedge\psi$ and $\varphi\vee\psi$. Both have presentations
of the form~\eqref{eq:formula}, as shown below. The resulting lattice
$\mathcal A$ has least element $\bot$ and greatest element $\top$,
given by the zero submodule and the whole module $\mathcal M^2$.

For ordinary matrices, projecting the solutions of
$\bA\bx+\bB\by=0$ onto $\bx$ subtracts the dimension of the
solutions with $\bx=0$. Rank-nullity gives
\[
 (2+b-\rank[\,\bA\ \bB\,])-(b-\rank\bB)
     =2-\rank[\,\bA\ \bB\,]+\rank\bB .
\]
The same expression with $\rho$ must depend only on the rule,
even when two presentations have different auxiliary variables.

\begin{lemma}\label{lem:valuation}
For a rule given by~\eqref{eq:formula}, the expression
\begin{equation}\label{eq:mu}
   \mu(\varphi)=2-\rho([\,\bA\ \bB\,])+\rho(\bB)
\end{equation}
defines an order-preserving function on $\mathcal A$ with
$\mu(\bot)=0$, $\mu(\top)=2$, and
\begin{equation}\label{eq:valuation}
   \mu(\varphi\wedge\psi)+\mu(\varphi\vee\psi)
      =\mu(\varphi)+\mu(\psi).
\end{equation}
\end{lemma}
We prove this lemma in \proofat{proof:valuation}{sec:valuation}.

Adding the dimensions lost by two rules in their intersection gives
the squared distance we need.

\begin{lemma}\label{lem:flag}
There are a separable Hadamard space $\Y$ and a map $\fun p:\mathcal A\to\Y$
such that for all $\varphi,\psi\in\mathcal A$,
\begin{equation}\label{eq:lattice-metric}
  \dist(\fun p(\varphi),\fun p(\psi))^2
     =\mu(\varphi)+\mu(\psi)-2\mu(\varphi\wedge\psi).
\end{equation}
\end{lemma}
We prove this lemma in \proofat{proof:flag}{sec:flag}.

\phantomsection\label{proof:metric}
\begin{proof}[Proof of Lemma~\ref{lem:metric}]
For vertex $i$ let $\varphi_i$ be the rule
$\varphi_i(\mathcal M)=\{(x,y)\in\mathcal M^2:y=\lambda_i x\}$.
The equation has a unit coefficient, so its matrix has rank one.
For the intersection, subtracting the first row from the second and
then clearing the first row by a column operation gives
\[
   \begin{pmatrix}1&-\lambda_i\\1&-\lambda_j\end{pmatrix}
       \ \longrightarrow\
   \begin{pmatrix}1&0\\0&\lambda_i-\lambda_j\end{pmatrix},
\]
where the columns are ordered as $y,x$. Consequently~\eqref{eq:mu} gives $\mu(\varphi_i)=1$ and
$\mu(\varphi_i\wedge\varphi_j)=1-\rho(\lambda_i-\lambda_j)$.
Taking $\X_G=\Y$ and $x_i=\fun p(\varphi_i)$ in~\eqref{eq:lattice-metric},
\[
  \dist(x_i,x_j)^2
   =2-2\big(1-\rho(\lambda_i-\lambda_j)\big)
   =2\rho(\lambda_i-\lambda_j).\qedhere
\]
\end{proof}

\subsection{The dimension formula}\label{sec:valuation}

The same submodule can have several systems of defining equations.
To compare two systems, we use the inclusion of their solution sets
on a module generated by the variables of the first system.

\phantomsection\label{proof:valuation}
\begin{proof}[Proof of Lemma~\ref{lem:valuation}]
Initially compute~\eqref{eq:mu} on presentations. The rank of
$[\,\bA\ \bB\,]$ lies between $\rho(\bB)$ and $2+\rho(\bB)$ by
column selection and the factorization
$[\,\bA\ \bB\,]=[\,\bA\ \bI\,](\bI_2\oplus\bB)$.
The equations $\bx=0$ and $0\bx=0$ give the stated endpoint values.

Suppose $\psi$ is given by $\bC\bx+\bD\bz=0$ with auxiliary vector
$\bz$. Imposing both systems gives the intersection, with matrix
\[
  \bZ=\begin{pmatrix}\bA&\bB&0\\\bC&0&\bD\end{pmatrix},
  \qquad
  \mu(\varphi\wedge\psi)=2-\rho(\bZ)+\rho(\bB)+\rho(\bD)
\]
for this presentation. Moving the $\bB$ columns to the front and applying
\eqref{eq:sylvester} gives
\[
  \rho(\bZ)=\rho\begin{pmatrix}\bB&\bA&0\\0&\bC&\bD\end{pmatrix}
   \ge\rho(\bB)+\rho([\,\bC\ \bD\,])
   \quad\Longrightarrow\quad
   \mu(\varphi\wedge\psi)\le\mu(\psi).
\]

Assume $\varphi\le\psi$. Form the quotient of the free module $R^{2+b}$
by the submodule generated by the rows of $[\,\bA\ \bB\,]$. In this
module the images of the first two generators form a tuple $\bx$,
and the remaining images form $\by$. By construction
$\bA\bx+\bB\by=0$, so there exists $\bz$ with $\bC\bx+\bD\bz=0$.
Writing its entries in terms of the generators gives a matrix $\bV$.
Each relation that holds in the quotient is a combination of the
defining rows. Thus there is a matrix $\bU$ over $R$ such that
\[
    [\,\bC\ 0\,]+\bD\bV=\bU[\,\bA\ \bB\,].
\]
Substituting $\bz=\bz'+\bV\binom{\bx}{\by}$ and subtracting $\bU$
times the first block row from the second now yields
\[
  \begin{pmatrix}\bI&0\\-\bU&\bI\end{pmatrix}
  \bZ\begin{pmatrix}\bI&0\\\bV&\bI\end{pmatrix}
  =[\,\bA\ \bB\,]\oplus\bD.
\]
Both changes are invertible, so $\mu(\varphi)=\mu(\varphi\wedge\psi)
\le\mu(\psi)$.
Applying this in both directions proves independence of the presentation.

For the sum, introduce an auxiliary pair $\bu$ and require
$\bA\bu+\bB\by=0$ and $\bC(\bx-\bu)+\bD\bz=0$.
Changing $(\bx,\bu)$ to $(\bu,\bx-\bu)$ is invertible, so the full
matrix has rank $\rho([\,\bA\ \bB\,])+\rho([\,\bC\ \bD\,])$.
Deleting the $\bx$ columns in the original presentation gives $\bZ$,
since $R$ has characteristic two. Hence
\[
  \mu(\varphi\vee\psi)
   =2-\rho([\,\bA\ \bB\,])-\rho([\,\bC\ \bD\,])+\rho(\bZ).
\]
Adding the intersection formula proves~\eqref{eq:valuation}.
\end{proof}

\subsection{The space of flags}\label{sec:flag}

Formula~\eqref{eq:lattice-metric} gives the desired squared distances
but supplies no points between the given ones. To interpolate two
submodules, keep their intersection at height one and vary the two
remaining heights from $1$ to $0$ and from $0$ to $1$. Recording the
sum of the submodules that reach each height gives a nested family.

For the resulting space to be geodesic we must interpolate any two
such families. We adapt Cornut's construction~\cite[Section~2.3.8,
Proposition~6]{Cornut} to allow unbounded chain lengths and inclusions
with no increase in dimension.

\Needspace{6\baselineskip}
\phantomsection\label{proof:flag}
\begin{proof}[Proof of Lemma~\ref{lem:flag}]
A \emph{flag} is a decreasing, left-continuous step function
$\fun F:(0,\infty)\to\mathcal A$ with finitely many steps, equal to
$\bot$ for all sufficiently large arguments. Decreasing means
$\fun F(t)\le\fun F(s)$ when $s\le t$, and we include each step's
right endpoint. For flags $\fun F,\fun G$ put
\begin{equation}\label{eq:pairing}
 \langle\fun F,\fun G\rangle=
     \int_0^\infty\!\!\int_0^\infty
       \mu(\fun F(s)\wedge\fun G(t))\,ds\,dt,\qquad
 \fun D(\fun F,\fun G)^2=
    \langle\fun F,\fun F\rangle+\langle\fun G,\fun G\rangle
       -2\langle\fun F,\fun G\rangle .
\end{equation}
The integrals are finite sums. We first show that each pair of flags
admits a common description by weighted Euclidean coordinates. We then
compare the resulting segment with an arbitrary third flag.

\paragraph{Step 1. Weights for two chains.}
List the distinct values of $\fun F$ and $\fun G$ in increasing order,
including $\bot,\top$ in both lists. Write
\[
  \bot=A_0<\cdots<A_r=\top,\qquad
  \bot=B_0<\cdots<B_\ell=\top .
\]
For $0\le i\le r$ and $0\le j\le \ell$, put $L_{ij}=A_i\wedge B_j$.
Order the grid $\mathcal P=\{1,\ldots,r\}\times\{1,\ldots,\ell\}$
coordinatewise. A down-set contains every grid point below each of
its members. For a down-set $\mathcal I$ let
$\fun L(\mathcal I)=\bigvee_{(i,j)\in\mathcal I}L_{ij}$, with empty join
$\bot$. If $(i,j)$ is minimal outside $\mathcal I$, then
\begin{equation}\label{eq:cell}
    L_{ij}\wedge \fun L(\mathcal I)=L_{i-1,j}\vee L_{i,j-1}.
\end{equation}
Both terms on the right are contained in the left side. For the reverse
inclusion, work in any module. Every $(u,v)\in\mathcal I$ has $u<i$
or $v<j$, so each element $\bx$ on the left is a sum
$\by+\bz$ with $\by\in A_{i-1}$ and $\bz\in B_{j-1}$, where we suppress
the argument $\mathcal M$. Since $\bx\in A_i\cap B_j$, we have
$\by=\bx-\bz\in B_j$ and $\bz=\bx-\by\in A_i$, as required.

By~\eqref{eq:valuation} and~\eqref{eq:cell}, adding this grid point
increases $\mu(\fun L(\mathcal I))$ by the nonnegative weight
\[
   w_{ij}=\mu(L_{ij})-\mu(L_{i-1,j})-\mu(L_{i,j-1})
                   +\mu(L_{i-1,j-1}).
\]
Indeed, $L_{i-1,j}\wedge L_{i,j-1}=L_{i-1,j-1}$. Adding one minimal
missing point at a time, and then using the dimension formula for the
union of two down-sets, gives
\begin{equation}\label{eq:weights}
  \mu(\fun L(\mathcal I))=\sum_{p\in\mathcal I}w_p,\qquad
  \mu(\fun L(\mathcal I)\wedge \fun L(\mathcal J))
        =\sum_{p\in\mathcal I\cap\mathcal J}w_p ,
\end{equation}
where $w_p=w_{ij}$ for $p=(i,j)$. The second equality uses
$\fun L(\mathcal I)\vee \fun L(\mathcal J)=\fun L(\mathcal I\cup\mathcal J)$.

\paragraph{Step 2. The segment between the flags.}
For nonnegative heights $\bc=(c_{ij})$ decreasing weakly in each
index, define the flag
$\fun F_{\bc}(s)=\fun L(\{p\in\mathcal P:c_p\ge s\})$.
Let $a_i$ be the length of the interval where $A_i\le\fun F(s)$ for
$i\ge1$, and define $b_j$ from $B_j,\fun G$ for $j\ge1$.
The heights $c_{ij}=a_i$ give $\fun F$ since $L_{i,\ell}=A_i$.
Likewise $c_{ij}=b_j$ gives $\fun G$.
For any two such arrays of heights $\bc,\bd$, integration
of~\eqref{eq:weights} gives
\begin{equation}\label{eq:euclidean}
 \langle\fun F_{\bc},\fun F_{\bd}\rangle=\sum_{p\in\mathcal P}w_pc_pd_p,
 \qquad
 \fun D(\fun F_{\bc},\fun F_{\bd})^2
     =\sum_{p\in\mathcal P}w_p(c_p-d_p)^2 .
\end{equation}
Thus the square in~\eqref{eq:pairing} is nonnegative for any pair of
flags. Take $\fun D$ to be its nonnegative square root. Interpolating
the heights by $c_{ij}(t)=(1-t)a_i+tb_j$ gives flags
$\fun M_t=\fun F_{\bc(t)}$ with
$\fun D(\fun M_s,\fun M_t)=|s-t|\fun D(\fun F,\fun G)$.

For the two vertex rules $\varphi_i,\varphi_j$, take flags equal
to the respective rule up to height one and to $\bot$ above it.
Their intersection has height one throughout the segment. The
other heights are $1-t$ and $t$, so for $0\le t\le1/2$,
\[
 \fun M_t(u)=
 \begin{cases}
    \varphi_i\vee\varphi_j & 0<u\le t,\\
    \varphi_i & t<u\le 1-t,\\
    \varphi_i\wedge\varphi_j & 1-t<u\le 1,\\
    \bot & u>1 .
 \end{cases}
\]
Exchanging $i,j$ and replacing $t$ by $1-t$ gives the second half of
the segment in Figure~\ref{fig:flags}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=9cm,y=3.5cm,font=\small,line join=round]
  \fill[black!9] (0,1)--(1,1)--(.5,.5)--cycle;
  \fill[black!5] (0,0)--(1,0)--(.5,.5)--cycle;
  \draw[black!55] (0,0) rectangle (1,1);
  \draw[line width=.8pt] (0,0)--(1,1) (0,1)--(1,0);
  \node at (.5,.841) {$\varphi_i\wedge\varphi_j$};
  \node at (.5,.159) {$\varphi_i\vee\varphi_j$};
  \node at (.12,.5) {$\varphi_i$};
  \node at (.88,.5) {$\varphi_j$};
  \path (0,1)--(.5,.5) node[sloped,below=1pt,pos=.57] {$u=1-t$};
  \path (.5,.5)--(1,1) node[sloped,below=1pt,pos=.42] {$u=t$};
  \draw[-{Stealth[length=5pt]}] (0,0)--(1.068,0) node[right] {$t$};
  \draw[-{Stealth[length=5pt]}] (0,0)--(0,1.16) node[above] {$u$};
  \node[below left] at (0,0) {$0$};
  \node[left] at (0,1) {$1$};
  \node[below] at (1,0) {$1$};
  \draw (.5,0)--(.5,-.03) node[below] {$1/2$};
\end{tikzpicture}
\caption{A vertical slice gives the flag at time $t$ between the graphs
of multiplication by $\lambda_i$ and $\lambda_j$. Their intersection
stays at height one. The two graphs contribute up to heights $1-t$
and $t$, respectively. On a sloping boundary take the value from below.}
\label{fig:flags}
\end{figure}

\paragraph{Step 3. Comparison with a third flag.}
The grid represents two flags at a time. To get~\eqref{eq:cat} for
an arbitrary third flag, we show that its pairing with $\fun M_t$
is concave in $t$.
Fix $C\in\mathcal A$. For each down-set put
$\fun h(\mathcal I)=\mu(C\wedge \fun L(\mathcal I))$. We claim
\begin{equation}\label{eq:supermodular}
  \fun h(\mathcal I)+\fun h(\mathcal J)
  \le\fun h(\mathcal I\cup\mathcal J)+\fun h(\mathcal I\cap\mathcal J).
\end{equation}
Indeed, $\fun L(\mathcal I\cap\mathcal J)\le \fun L(\mathcal I)\wedge \fun L(\mathcal J)$
and the two have the same value by~\eqref{eq:weights}. Meeting them with
$C$ preserves this equality, since for $U\le V$ the dimension formula
gives
\[
   0\le\mu(C\wedge V)-\mu(C\wedge U)
       =\mu(V)-\mu(U)-\mu(C\vee V)+\mu(C\vee U)
       \le\mu(V)-\mu(U).
\]
Now apply~\eqref{eq:valuation} to $C\wedge \fun L(\mathcal I)$ and
$C\wedge \fun L(\mathcal J)$. Their join is contained in
$C\wedge \fun L(\mathcal I\cup\mathcal J)$, proving~\eqref{eq:supermodular}.

To pass from~\eqref{eq:supermodular} to concavity, order the grid points $p_1,\ldots,p_{r\ell}$ so that every prefix
$\mathcal I_k=\{p_1,\ldots,p_k\}$ is a down-set, starting with
$\mathcal I_0=\varnothing$. We have
\begin{equation}\label{eq:concave}
  \int_0^\infty \fun h(\{p:c_p\ge s\})\,ds
   =\min_{(p_k)}\sum_{k=1}^{r\ell}c_{p_k}
     \big(\fun h(\mathcal I_k)-\fun h(\mathcal I_{k-1})\big),
\end{equation}
where the minimum ranges over these orders. To prove this, fix $s$
and put $\mathcal J=\{p:c_p\ge s\}$. When $p_k\in\mathcal J$, apply
\eqref{eq:supermodular} to $\mathcal I_{k-1}$ and $\mathcal I_k\cap\mathcal J$.
Their union is $\mathcal I_k$, so
\[
   \fun h(\mathcal I_k)-\fun h(\mathcal I_{k-1})
    \ge\fun h(\mathcal I_k\cap\mathcal J)-\fun h(\mathcal I_{k-1}\cap\mathcal J).
\]
Summing over these $k$ gives at least $\fun h(\mathcal J)$, since
the other steps do not change the intersection and
$\fun h(\varnothing)=0$. Integrating proves the upper bound on the
integral in~\eqref{eq:concave} for every order. Sorting by decreasing
height and breaking ties in an order respecting the grid makes every
level set a prefix, so equality holds.

The right side of~\eqref{eq:concave} is a minimum of linear
functions, hence concave. Take $C=\fun Z(u)$ for a third flag
$\fun Z$ and integrate in $u$. Together with~\eqref{eq:euclidean}
this gives
\begin{align*}
 \langle\fun M_t,\fun Z\rangle
    &\ge (1-t)\langle\fun F,\fun Z\rangle+t\langle\fun G,\fun Z\rangle,\\
 \langle\fun M_t,\fun M_t\rangle
    &=(1-t)\langle\fun F,\fun F\rangle+t\langle\fun G,\fun G\rangle
          -t(1-t)\fun D(\fun F,\fun G)^2.
\end{align*}
Substitution in~\eqref{eq:pairing} yields
\begin{equation}\label{eq:flag-cat}
  \fun D(\fun Z,\fun M_t)^2
   \le (1-t)\fun D(\fun Z,\fun F)^2+t\fun D(\fun Z,\fun G)^2
                   -t(1-t)\fun D(\fun F,\fun G)^2 .
\end{equation}

\paragraph{Step 4. The metric and its completion.}
For $0<t<1$, the left side of~\eqref{eq:flag-cat} is nonnegative, so
\[
  \fun D(\fun F,\fun G)^2
  \le\inf_{0<t<1}\left(\frac{\fun D(\fun Z,\fun F)^2}{t}
             +\frac{\fun D(\fun Z,\fun G)^2}{1-t}\right)
  =\big(\fun D(\fun Z,\fun F)+\fun D(\fun Z,\fun G)\big)^2 .
\]
The infimum follows by Cauchy--Schwarz, with endpoint limits if a
distance vanishes. This proves the triangle inequality. Identify flags
at distance zero. The resulting metric space has the constant-speed
segments constructed above and satisfies~\eqref{eq:cat}.

Let $\Y$ be its completion. To see that the segments extend, take
Cauchy sequences of endpoints $\fun F_i,\fun G_i$ and their segments
$\fun M_{i,t}$. Put $a=\lim_i\fun D(\fun F_i,\fun G_i)$.
As $i,j\to\infty$, the distances of $\fun M_{j,t}$ to $\fun F_i$
and $\fun G_i$ tend to $ta$ and $(1-t)a$, respectively, by the triangle
inequality. Applying~\eqref{eq:flag-cat} on segment $i$ with third
point $\fun M_{j,t}$ gives
\[
  \limsup_{i,j\to\infty}\fun D(\fun M_{j,t},\fun M_{i,t})^2
   \le \big((1-t)t^2+t(1-t)^2-t(1-t)\big)a^2=0 .
\]
Taking limits preserves the constant speed and~\eqref{eq:flag-cat}.
Thus $\Y$ is Hadamard. Since $R$ is finite, only countably many
matrices occur in~\eqref{eq:formula}. Flags with rational step endpoints
are therefore countable, and they are dense by~\eqref{eq:euclidean}.

Finally, let $\fun p(\varphi)$ be the image in $\Y$ of the flag equal
to $\varphi$ on $(0,1]$ and $\bot$ elsewhere. The pairing of two such
flags is $\mu(\varphi\wedge\psi)$, so~\eqref{eq:pairing} gives
\eqref{eq:lattice-metric}.
\end{proof}

\section{The logarithmic lower bound}\label{sec:boost}

Combining the points from Theorem~\ref{thm:bridge} with the communication
bound in~\eqref{eq:cost} rules out expanders in the product space $\X$.
It remains to improve $\sqrt{\log n}$ to $\log n$. To prove
Proposition~\ref{prop:boost}, we show that a single graph with
$\gamma(G,\Y)$ too small would generate such a sequence in $\Y$.

The zigzag product of Reingold, Vadhan, and Wigderson~\cite{RVW}
increases the number of vertices while controlling the degree.
Following the iteration of Mendel and Naor~\cite[Theorem~3.2]{MN15},
we alternate this product with a walk that reduces the Poincar\'e
constant. The length of this walk determines the final bound.

\subsection{Two lists of points}\label{sec:two-lists}

Fix the Hadamard space $\Y$ in Proposition~\ref{prop:boost}. For a
symmetric stochastic matrix $\bA$ on a finite set, let $\E_{\bA}$ average
over a uniform index $i$ and an index $j$ drawn from row $i$ of $\bA$.
Let $\E_{i,j}$ denote the average over two independent uniform indices.
Write $\gamma(\bA)$ for the constant in~\eqref{eq:poincare} in $\Y$.
The zigzag product uses the least constant $\gamma_+(\bA)$ such that
\[
  \E_{i,j}\dist(y_i,x_j)^2
    \le\gamma_+(\bA)\,\E_{\bA}\dist(y_i,x_j)^2
\]
for every two lists of points $(y_i),(x_i)$ in $\Y$. Taking the lists
equal gives $\gamma(\bA)\le\gamma_+(\bA)$. We also write a graph in
place of its walk matrix.

Let $L$ be an $m$-regular graph on $\ell$ vertices and let $H$ be a
$q$-regular graph on $\{1,\ldots,m\}$. Label the incident edge ends
at each vertex $v$ of $L$ by $1,\ldots,m$. Pairing the two ends of
each edge gives an involution $\sigma$ on pairs $(v,i)$, fixing loop
labels. Replace each vertex by a copy of $H$ on its labels.

A step of the \emph{zigzag product} $L\zz H$ changes the label in
the first copy of $H$, follows the resulting edge of $L$, and changes
the label in the new copy of $H$. If $\sigma(v,j)=(w,h)$, the step is
\[
  (v,i)\xrightarrow{\ H\ }(v,j)
       \xrightarrow{\ \sigma\ }(w,h)
       \xrightarrow{\ H\ }(w,r).
\]
Only the two steps in $H$ involve choices, so $L\zz H$ has $\ell m$
vertices and degree $q^2$, independently of the degree $m$ of $L$.
Figure~\ref{fig:zigzag} illustrates this separation of size and degree.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
  stepedge/.style={line width=1pt,-{Stealth[length=6.5pt,width=5pt]},
                   shorten <=2pt,shorten >=3pt}]
  \foreach \shift/\vertex in {0/v,6.5/w}{
    \begin{scope}[xshift=\shift cm]
      \coordinate (\vertex1) at (0,1.04);
      \coordinate (\vertex2) at (1.6,0);
      \coordinate (\vertex3) at (0,-1.04);
      \coordinate (\vertex4) at (-1.6,0);
      \draw[black!52,line width=.65pt]
         (\vertex1)--(\vertex2)--(\vertex3)--(\vertex4)--cycle;
      \foreach \index/\place in {1/above,2/below right,3/below,4/above left}{
        \fill (\vertex\index) circle (1.7pt)
           node[\place,inner sep=3pt] {$(\vertex,\index)$};
      }
    \end{scope}
  }
  \draw[stepedge] (v1)--node[above=2pt,sloped] {$H$} (v2);
  \draw[stepedge] (v2)--node[above=2pt] {$\sigma$} (w4);
  \draw[stepedge] (w4)--node[below=2pt,sloped] {$H$} (w3);
\end{tikzpicture}
\caption{One step of $L\zz H$ when $H$ is a four-cycle and
$\sigma(v,2)=(w,4)$. The two steps in $H$ each have two choices.
The middle step follows the edge of $L$ selected by the first step.
Only that edge of $L$ is shown.}
\label{fig:zigzag}
\end{figure}

For the walk matrix $\bB$ of $H$ and permutation matrix $\bD$ of
$\sigma$, the product walk has symmetric matrix
$(\bI_\ell\otimes\bB)\bD(\bI_\ell\otimes\bB)$.
The cost of the two label changes in the Poincar\'e inequality is
controlled by Mendel and Naor~\cite[Theorem~1.3]{MN14}. Applied to
the kernel $\dist^2$ on $\Y$, their inequality gives
\begin{equation}\label{eq:zigzag}
    \gamma_+(L\zz H)\le \gamma_+(L)\gamma_+(H)^2 .
\end{equation}

Repeated products could multiply the bound by $\gamma_+(H)^2$
at each step. Between products we therefore take a sufficiently
long walk. The next lemma uses the ordinary Poincar\'e constant
to control two lists after a single power of the lazy walk. Its
proof uses a barycenter argument related to that of
OpenAI~\cite[Section~11.1]{Geometry}.

\begin{lemma}\label{lem:lazy}
Let $\bA$ be symmetric and stochastic with $\gamma(\bA)<\infty$.
For $\bP=(\bI+\bA)/2$ and every positive integer
$t\ge48\gamma(\bA)$, we have $\gamma_+(\bP^t)\le4$.
\end{lemma}
We prove this lemma in \proofat{proof:lazy}{sec:walk}.

\subsection{Iteration from a single graph}\label{sec:iteration}

\phantomsection\label{proof:boost}
\begin{proof}[Proof of Proposition~\ref{prop:boost}]
Let $\bA$ be the walk matrix of $G$ and assume
$\gamma=\gamma(\bA)<\infty$. Testing one vertex against the rest
gives $2(n-1)/n^2\le 2\gamma/n$, so $\gamma\ge1/2$.
Take $t=\lceil48\gamma\rceil\le50\gamma$ and $q=(2d)^t$.
Since $q((\bI+\bA)/2)^t=(d\bI+d\bA)^t$ has integer entries, this
walk defines a $q$-regular graph $H$ on $n$ vertices with
$\gamma_+(H)\le4$ by Lemma~\ref{lem:lazy}.

We use $H$ for both label changes at every iteration. To see when
this is possible, put $k=48\cdot128$ and $m=(2q^2)^k$. Suppose
$n\ge m$. Start with a single vertex with $q^2$ loops. Its two-list
constant is one. Given a $q^2$-regular graph on $\ell$ vertices with
two-list constant at most $128$, Lemma~\ref{lem:lazy} makes its
$k$-step lazy walk an $m$-regular graph with two-list constant at most
$4$. Denote its walk matrix by $\bC$.

Since $H$ has $n$ vertices, we need exactly $n$ labels at each vertex. Repeat every
edge $\lfloor n/m\rfloor$ times and fill the remaining degree with
loops. The resulting graph $L$ has walk matrix
\[
  \alpha\bC+(1-\alpha)\bI,\qquad
  \alpha=\frac{m\lfloor n/m\rfloor}{n}\ge\tfrac12 .
\]
The edge average is at least $\alpha$ times the old average, so
$\gamma_+(L)\le4/\alpha\le8$. By~\eqref{eq:zigzag}, the next graph satisfies
\[
  |\V(L\zz H)|=\ell n,\qquad \deg(L\zz H)=q^2,\qquad
  \gamma_+(L\zz H)\le8\cdot4^2=128 ,
\]
where $\V(L\zz H)$ denotes its vertex set.
After $j$ iterations the order is $n^j$ while the degree and the
two-list bound are fixed, contrary to the hypothesis. Therefore $n<(2q^2)^k$, and
\[
    \log n< k\big(1+2t\log(2d)\big)\le 102 k\,\gamma\log(2d).\qedhere
\]
\end{proof}

\subsection{A power of the lazy walk}\label{sec:walk}

We follow the spread of the points reached from each starting vertex.
If the average spread is small, the centers for different starting
vertices must still be far apart. The Poincar\'e inequality then forces
the spread to increase at the next step.

\phantomsection\label{proof:lazy}
\begin{proof}[Proof of Lemma~\ref{lem:lazy}]
For a finitely supported random point $x$ of $\Y$, its barycenter $o$
is the unique minimizer of $\E\dist(x,z)^2$ over $z\in\Y$.
Indeed, the midpoint case of~\eqref{eq:cat} makes every minimizing
sequence Cauchy and gives uniqueness. Completeness and continuity give
existence. Apply~\eqref{eq:cat} along the segment from $o$ to $z$,
take expectations, and use minimality at $o$. Dividing by the segment
parameter and letting it tend to zero gives
\begin{equation}\label{eq:barycenter}
    \E\dist(x,z)^2\ge\E\dist(x,o)^2+\dist(o,z)^2 .
\end{equation}

\paragraph{Growth of the average variance.}
For a list $(x_i)$ let $o$ be its uniform barycenter and
$v=\E_i\dist(x_i,o)^2$. For every integer $s\ge0$, let $z_i(s)$ be
the barycenter of $x_j$ when $j$ is drawn from row $i$ of $\bP^s$.
Put $f_s=\E_{\bP^s}\dist(x_j,z_i(s))^2$.
Testing each row at $o$ in~\eqref{eq:barycenter} gives
\begin{equation}\label{eq:variance}
   f_s+\E_i\dist(z_i(s),o)^2\le v ,
\end{equation}
since the walk preserves the uniform distribution. For a walk of
$s+1$ steps, first take one step from $i$ to $j$. Test the remaining
$s$-step distribution from $j$ at $z_i(s+1)$. Averaging
\eqref{eq:barycenter} yields
\begin{equation}\label{eq:growth}
   f_{s+1}-f_s
    \ge \E_{\bP}\dist(z_j(s),z_i(s+1))^2
    \ge \tfrac14\E_{\bA}\dist(z_i(s),z_j(s))^2 .
\end{equation}
Indeed, the stay and move contributions satisfy
\begin{align*}
 2\E_{\bP}\dist(z_j(s),z_i(s+1))^2
    &=\E_{\bA}\big[\dist(z_i(s),z_i(s+1))^2+
                      \dist(z_j(s),z_i(s+1))^2\big]\\
    &\ge \tfrac12\E_{\bA}\dist(z_i(s),z_j(s))^2 .
\end{align*}

Let $w_s$ be the average squared distance of $z_i(s)$ to their uniform
barycenter. Testing at an independent uniform $z_j(s)$ and using
\eqref{eq:poincare} and~\eqref{eq:growth} gives
\[
  w_s\le\E_{i,j}\dist(z_i(s),z_j(s))^2
      \le4\gamma(\bA)(f_{s+1}-f_s).
\]
Let $o_s$ be this barycenter. Both marginals of the $s$-step walk
are uniform. Testing $(x_j)$ at $o_s$ and using the triangle inequality
in $L^2$ gives
\[
 \sqrt v\le\big(\E_{\bP^s}\dist(x_j,o_s)^2\big)^{1/2}
   \le\sqrt{f_s}+\big(\E_i\dist(z_i(s),o_s)^2\big)^{1/2}
   =\sqrt{f_s}+\sqrt{w_s}.
\]

If $v=0$, the $x_j$ coincide and the two averages in the definition
of $\gamma_+$ are equal. Otherwise $\gamma=\gamma(\bA)>0$.
Write $\delta_s=1-f_s/v\in[0,1]$. Since
$\sqrt v-\sqrt{f_s}\ge\sqrt v\,\delta_s/2$, we get
\[
   \delta_{s+1}\le\delta_s-\frac{\delta_s^2}{16\gamma},
   \qquad \delta_t\le\frac{16\gamma}{16\gamma+t}\le\frac14 .
\]
Indeed, $\delta_0=1$ and
$\delta_{s+1}^{-1}-\delta_s^{-1}\ge1/(16\gamma)$ while
$\delta_{s+1}>0$. Once $\delta_s$ vanishes it stays zero.

\paragraph{The second list.}
For an arbitrary list $(y_i)$ set $b=\E_i\dist(y_i,o)^2$.
By~\eqref{eq:variance}, the root mean square distance from $z_i(t)$
to $o$ is at most $\sqrt{\delta_t v}$. Using $y_i$ as the test point
in each row of~\eqref{eq:barycenter} and then the reverse triangle
inequality in $L^2$, we obtain
\[
  \E_{\bP^t}\dist(y_i,x_j)^2
   \ge (1-\delta_t)v+
         \max\{0,\sqrt b-\sqrt{\delta_t v}\}^2
   \ge (1-\sqrt{\delta_t})(v+b).
\]
For $b\ge\delta_t v$, expand and use $2\sqrt{bv}\le b+v$.
For $b<\delta_t v$, use
$1-\delta_t\ge(1-\sqrt{\delta_t})(1+\delta_t)$.
Since $\delta_t\le1/4$, comparison through $o$ now gives
\[
  \E_{i,j}\dist(y_i,x_j)^2\le 2(v+b)
     \le4\,\E_{\bP^t}\dist(y_i,x_j)^2 .\qedhere
\]
\end{proof}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{alpha}
\bibliography{04_references}
\end{document}